\documentclass[11pt,a4paper]{article}
\usepackage[width=152mm,height=241mm,headheight=15pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,fancyhdr,microtype,iftex}
\ifPDFTeX
 \usepackage[T1]{fontenc}\usepackage{lmodern}
\else
 \usepackage{fontspec}
\fi
\usepackage{hyperref}
\definecolor{ink}{HTML}{193A54}\definecolor{sea}{HTML}{006660}
\hypersetup{colorlinks=true,urlcolor=sea,citecolor=sea,linkcolor=ink,bookmarksnumbered=true,
pdftitle={Transition Ranks and Sharp Thresholds in the Partition Graph},pdfauthor={Fedor B. Lyudogovskiy},
pdfsubject={Changes in three vertex invariants under a cell move},
pdfkeywords={Integer partitions, partition graph, transition rank, cell moves, hook lengths}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\one}{\mathbf{1}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\ww}[1]{\mathtt{#1}}
\renewcommand{\arraystretch}{1.1}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Transition Ranks and Sharp Thresholds\\[3pt]in the Partition Graph\par}
\vspace{10pt}
{\large Fedor B. Lyudogovskiy\par}
\vspace{2pt}
{\small\href{https://orcid.org/0000-0001-6405-8744}{ORCID 0000-0001-6405-8744}\par}
\end{center}
\begin{abstract}
Choose an undirected edge uniformly at random in the graph of partitions of \(n\ge2\) joined by single-cell moves. We track the number of distinct part sizes, the vertex degree and the local simplicial dimension. The \emph{transition rank} counts how many of these quantities change along the edge. The limiting probabilities of ranks zero to three are \(59/225,\ 107/450,\ 0,\ 1/2\), respectively.

The proportion of edges of rank three exceeds one half exactly when \(n\ge2128\). We determine the sign of every successive difference. The proportion increases strictly from \(n=35\) to its unique maximum at \(n=3815\) and decreases strictly thereafter. Edges of ranks two and three together form a strict majority except at \(n=2,5\).

The number of part sizes changes on a majority of edges for every \(n\ge16\). Moves that change this number but preserve dimension explain the delay to \(2128\). They account for about \(85\%\) of edges of rank two in the limit. The probability of rank two is \(c\exp(-\gamma\sqrt n)(1+O(n^{-1/2}))\), where \(c\approx1.26508\) and \(\gamma\approx0.16262\). We also determine the maximum jumps in degree and dimension and classify normalised jumps using cumulative hook counts. The threshold proofs combine analytic bounds with exact integer computations.
\end{abstract}
{\small\noindent\textbf{2020 Mathematics Subject Classification.} Primary 05A17. Secondary 11P82, 60C05.\par
\noindent{\textbf{Keywords.} Integer partitions, partition graph, transition rank, cell moves, hook lengths.\par}}

\section{Three changes in one move}\label{intro}
Move the cell in the second row of \((2,1)\) to the end of the first row. The resulting partition \((3)\) has just one part size. In the graph on the three partitions of \(3\), this move takes us from the middle of a path to an end, so the degree also drops by one. The largest clique through either vertex is an edge, of dimension one. Exactly two of the three quantities change. As the area grows, this becomes the rarest of the four possibilities.

The vertices of \(G_n\) are the partitions \(\lambda\vdash n\), identified with their Ferrers diagrams in English convention. Two distinct vertices are adjacent if each diagram has one cell outside the other. Equivalently, shorten one row by one and lengthen another by one, allowing a new row of initial length zero. Delete any empty row and sort the parts. Equal parts are indistinguishable. In answer to a question of Wilf, Savage \cite{savage} gave a way to list all partitions of a fixed integer so that consecutive partitions are adjacent. We ask how often each kind of change occurs over the entire edge set. Write
\[
 d(\lambda)=\#\{i\ge1:m_i(\lambda)>0\},\qquad D(\lambda)=\deg_{G_n}(\lambda),
 \qquad \delta(\lambda)=\max_{\lambda\in Q}(|Q|-1),
\]
where \(m_i\) is the multiplicity of \(i\) and \(Q\) ranges over cliques. We call \(d\) the \emph{support size} and \(\delta\) the \emph{local simplicial dimension}.

Write \(\Delta f=f(\mu)-f(\lambda)\) on \(\lambda\to\mu\). The \emph{transition rank} (or simply \emph{rank}) of an edge is the number of non-zero coordinates of
\begin{equation}\label{raw}
                (\Delta d,\Delta D,\Delta\delta).
\end{equation}
Reversal changes all three signs and preserves the rank. This is the transition rank of \cite[Definition 5.2]{jumps}, with the coordinates permuted and \(\sigma,d\) renamed \(d,D\).

Write \(E(n)\) for the number of unordered edges and \(U_j(n)\) for the number of edges of rank \(j\), denoted by \(T_j(n)\) in \cite{jumps}. A proportion with denominator \(E(n)\) refers to a uniformly chosen edge and requires \(n\ge2\).

Does the proportion of edges of rank three approach one half from above or below? Theorem~\ref{ranks} locates the change of sign. Theorem~\ref{peak} determines the sign of every successive difference.
\begin{thm}[Ranks and the majority]\label{ranks}
Put \(C=\pi^2/6\) and \(t=\sqrt{C/n}\). Then
\begin{equation}\label{limits}
 \frac{(U_0(n),U_1(n),U_2(n),U_3(n))}{E(n)}
 \longrightarrow \left(\frac{59}{225},\frac{107}{450},0,\frac12\right).
\end{equation}
More precisely,
\[
 \frac{U_3(n)}{E(n)}=\frac12+\frac{t}{60}+O(t^2),\qquad
 2U_3(n)-E(n)
 \begin{cases}<0& (2\le n\le2127),\\ >0& (n\ge2128).\end{cases}
\]
\end{thm}

Why does rank three become a majority so late? Let \(J_0(n)\) count edges with \(\Delta d=0\). The complementary class forms a strict majority for all \(n\ge16\), with \(16\) best possible \cite[Theorem 1]{sizes}. We recover this threshold in Section~\ref{finite}. Whenever \(d\) changes, \(D\) changes too (Proposition~\ref{signs}), but \(\delta\) can stay fixed, as in the opening example. Define
\begin{align}
 L_n&=\#\{\text{edges with }\Delta d\ne0,\ \Delta\delta=0\},\nonumber\\
 X_n&=\#\{\text{edges with }\Delta\delta\ne\Delta d\},\quad
 M_n=E(n)-2J_0(n).\label{loss}
\end{align}
Call the edges counted by \(L_n\) \emph{losses}. Since \(U_3(n)=E(n)-J_0(n)-L_n\),
\begin{equation}\label{balance}
 \frac{U_3(n)}{E(n)}-\frac12=\frac{M_n}{2E(n)}-\frac{L_n}{E(n)}.
\end{equation}
From \(2127\) to \(2128\) both terms on the right decrease. The loss proportion falls by more, reversing the sign of the difference (Table~\ref{crossing}).

\begin{table}[htbp]\centering
\caption{Excess over one half, in parts per million. The last column is the difference of the two preceding columns, calculated before rounding.}\label{crossing}
\smallskip
\begin{tabular}{@{}rrrr@{}}\toprule
 \(n\)&\(10^6 M_n/(2E)\)&\(10^6 L_n/E\)&\(10^6(U_3/E-1/2)\)\\\midrule
 1000&848.263&5548.772&\(-4700.509\)\\
 2127&544.713&545.290&\(-0.577\)\\
 2128&544.566&544.340&\(0.226\)\\
 3000&447.905&135.256&\(312.649\)\\\bottomrule
\end{tabular}
\end{table}

What distinguishes a loss from a move of rank three? For a uniformly chosen vertex, \(\delta-d\) tends to one in probability by Proposition~\ref{vertex}, Lemma~\ref{coarse} and \eqref{Eas}. The exceptions to \(\delta=d+1\) are precisely the partitions in which every repeated size \(i>1\) has \(i-1\) present. We call these partitions \emph{admissible} and write \(A_n\) for their number, with \(A_0=1\). Every loss has at least one admissible endpoint. When exactly one endpoint is admissible, we orient the edge away from it.

\begin{thm}[Exceptional edges]\label{rare}
Define
\begin{equation}\label{Cseries}
 C_* = C-\sum_{j\ge1}\frac{\binom{2j}{j}}{4j^2\binom{3j}{j}},
 \qquad t_*=\sqrt{C_*/n},\qquad
 \gamma=2(\sqrt C-\sqrt{C_*}).
\end{equation}
Then \(0<C_*<C\) and
\begin{equation}\label{asA}
 A_n=\frac{A\sqrt{C_*}}{2\pi\sqrt2\,n}\e^{2\sqrt{C_*n}}
        \bigl(1+\kappa t_*+O(t_*^2)\bigr).
\end{equation}
For each of the three pairs \((Y_n,J)\in\{(X_n,J_X),(U_2(n),J_2^*),(L_n,J_L)\}\), we have
\begin{align}
 Y_n&=\frac{AJ}{2\pi\sqrt{2C_*}}\,\e^{2\sqrt{C_*n}}
          \bigl(1+O(n^{-1/2})\bigr),\label{asY}\\
 \frac{Y_n}{E(n)}
     &=2AJ\sqrt{C/C_*}\,\e^{-\gamma\sqrt n}
          \bigl(1+O(n^{-1/2})\bigr).\label{asShare}
\end{align}
Here \(A\) and \(\kappa\) are the amplitude and first relative correction for admissible partitions, defined in \eqref{constants}. Each \(J\) is a positive sum of products of integrated local weights for the two marked moves, as in \eqref{Jdef}.
\end{thm}

In particular \(L_n/U_2(n)\to J_L/J_2^*\). By \eqref{asShare} the loss term in \eqref{balance} is smaller than every power of \(t\) as \(n\to\infty\). Its exact values matter at the crossing.

\paragraph{Scope.}
We use the numbering of \cite[\S8.6]{jumps}. For Problems 8.1 and 8.2, Theorem~\ref{max} determines both maxima at every area \(n\ge2\). The uniform bound of two for dimension and an infinite family attaining it are due to the trureturing project \cite[Theorem 1.1]{omega}. The question of concentration near layer boundaries in Problem 8.2 remains open here.

For Problem 8.3, Theorem~\ref{classification} classifies the triples obtained by replacing \(\Delta D\) with \(\Delta K_2\), the change in the number of cells of hook length at most two. We leave the classification of the original triples at each area open. Rank always refers to \eqref{raw}.

For Problem 8.4, Theorems~\ref{ranks} and~\ref{rare} together with \eqref{Eas} give asymptotics for all four counts. Section~\ref{finite} settles the majority question for mixed edges and Section~\ref{monotone} locates the maximum proportion of edges of rank three. For Problem 8.5, every degree jump of magnitude greater than two requires a change in \(d\).

For Problem 8.6, the conditioning event \(\Delta d\ne0\) is empty at \(n=2\). It has positive probability for \(n\ge3\), as witnessed by \((n)\to(n-1,1)\). In this range the conditional probability of preserving dimension given a change in \(d\) is
\[
 \frac{L_n}{E(n)-J_0(n)}\sim 2\frac{L_n}{E(n)}
 \qquad(n\to\infty).
\]
Thus almost every edge on which \(d\) changes crosses a dimension threshold. Localisation of large jumps (8.7), gradient corridors (8.8), reconstruction (8.9) and the relation to global topology (8.10) lie outside the scope of this paper.

\paragraph{Guide to the proofs.}
We view an edge in three ways. Two additions to the intersection of its endpoints give the hook marks in Sections~\ref{local}--\ref{random}. Starting at an admissible endpoint lets us count rare events in Section~\ref{avoid}. Two deletions from the union give the exact counts in Section~\ref{majority}. Both threshold proofs use only the coarse bound on \(A_n\) in Lemma~\ref{coarse} and are independent of Theorem~\ref{rare}.

We use \(t=\sqrt{C/n}\) for unrestricted asymptotics, \(t_*=\sqrt{C_*/n}\) under the corner restriction and \(\tau=\sqrt{C/(n-1/24)}\) for explicit bounds. The shift absorbs the linear term in the eta transformation. We write \(\ii\) for the imaginary unit.

\section{Local formulae and sharp jumps}\label{local}
At each positive size put \(I_i=\one_{m_i>0}\), with \(I_0=1\) and \(m_0=\infty\). Write \(H_h\) for the number of cells of hook length \(h\) and \(K_h=\sum_{j=1}^hH_j\). In particular \(H_1=K_1=d\). A staircase is \((s,s-1,\ldots,1)\), of area \(T_s=s(s+1)/2\).

\begin{prop}\label{vertex}
For a non-empty partition,
\begin{align}
 H_2&=\sum_{i\ge1}\bigl(\one_{m_i\ge2}+I_i(1-I_{i-1})\bigr),
 &D&=d(d-1)+H_2,\label{degree}\\
 \eps:=\delta-d&=
 \begin{cases}
 -1&\text{for a staircase},\\
  1&\text{if some } i>1 \text{ has }m_i\ge2,\ m_{i-1}=0,\\
  0&\text{otherwise}.
 \end{cases}\label{epsilon}
\end{align}
\end{prop}
\begin{proof}
The two terms in \(H_2\) count vertical and horizontal hooks. At an occupied size \(i\), shortening a row changes \(d\) by \(\one_{m_i\ge2}-I_{i-1}\). The resulting predecessor \(\nu\) has \(d(\nu)+1\) extensions, one of them the initial vertex. Distinct predecessors give disjoint lists of neighbours, since the intersection of the endpoints recovers \(\nu\). Summing \(d(\nu)\) gives \eqref{degree}, a hook form of the degree formula in \cite[\S3]{localpaper}.

Every clique is contained among the extensions of one predecessor or the deletions from one successor \cite[Theorem 3.6]{clique}. Indeed, from a fixed vertex in the clique, two different exchanges are adjacent to each other precisely when they share the deleted or the inserted cell. Such pairs form edges of a bipartite graph. In this auxiliary graph two intersecting edges force every edge meeting both to contain their common endpoint, since a triangle is impossible. A singleton clique lies among the extensions of any predecessor of its vertex. The two vertices of an edge extend their common predecessor. Hence, as in \cite[Proposition 5.4]{localpaper},
\[
 \delta(\lambda)=\max\left\{\max_{\nu\lessdot\lambda}d(\nu),\
                       \max_{\xi\gtrdot\lambda}(d(\xi)-1)\right\},
\]
where a cover adds one cell. The second maximum is at most \(d\). A deletion gains a size precisely at a repeat above a gap, and every deletion loses a size precisely on a staircase. For a staircase with \(s\) sizes, adding to a row of length \(i\) loses a size if \(1\le i<s\), since the single \(i\) disappears and \(i+1\) is present. For \(i=0\) or \(i=s\) the count is unchanged. The second maximum is attained, for example, by adding a new row. Hence both maxima for a staircase are \(d-1\). This proves \eqref{epsilon}.
\end{proof}

In the other direction, adding to a row of length \(i\) with \(I_i=1\), including \(i=0\), changes \(d\) by \(1-I_{i+1}-\one_{m_i=1}\). If \(u,v\) count the positive and negative changes, respectively, summing once per length gives \(u-v=1+H_2-d\). For the corresponding rule for a whole transfer, including coincident lengths, see \cite[Theorem 3.4]{support}. We need the joint behaviour of these changes and longer hook counts.

\begin{lem}[Marks on the boundary]\label{boundary}
Place particles at the integers \(\lambda_j+1-j\), \(j\ge1\), extending \(\lambda\) by zeros. Let \(\eta_k\) denote occupation of \(k\). An addition changes \(10\) at \(i,i+1\) into \(01\), and its mark at depth \(h\ge1\) is
\begin{equation}\label{mark}
 B_h(i):=\Delta_{\rm add}K_h=\eta_{i-h}-\eta_{i+1+h}.
\end{equation}
Thus \(|\Delta K_h|\le2\) on any edge. If \(r=d(\lambda)\) and \(s=d(\mu)\), then
\begin{equation}\label{recover}
 \Delta D=(r+s-2)(s-r)+\Delta K_2 .
\end{equation}
\end{lem}
\begin{proof}
Tracing the horizontal and vertical steps of the boundary locates the holes at \(a-\lambda'_a\), \(a\ge1\), where \(\lambda'\) is the conjugate partition. The hole precedes the \(j\)th particle precisely for a cell \((j,a)\), and their distance is its hook length. For background on short hooks and boundary counts see \cite{ak,mixed}. In counting hole--particle pairs at distance at most \(h\), the swap creates one internal pair. On the left the moving particle loses just the possible hole at \(i-h\), and on the right the moving hole loses just the possible particle at \(i+1+h\). This gives \eqref{mark}. Subtract the marks of the two additions to the intersection. Now \(D=d(d-2)+K_2\) gives \eqref{recover}.
\end{proof}

We call the move \emph{upwards} if the receiving row was at least as long as the donor. The inserted cell then lies above and strictly to the right of the deleted cell. Otherwise a non-trivial move is downwards. Transposition interchanges the directions and preserves all the vertex statistics just used.

\begin{prop}[Signs]\label{signs}
If \(\Delta d>0\), then \(\Delta D>0\) and \(\Delta\delta\ge0\). If \(\Delta d=0\), then \(|\Delta D|\le2\). On all edges \(|\Delta\delta|\le2\).
\end{prop}
\begin{proof}
When \(d\) is fixed, \eqref{recover} gives the bound two. For a gain of at least one size it gives a strictly positive degree jump unless \(r=1,s=2\). In this last case the source is a rectangle, of degree at most two. A partition with two sizes has degree at least three except for \((2,1)\), whose two neighbours have degree one.

For a gain of two sizes, the common predecessor has \(r+1\) sizes, so the smaller endpoint has \(\eps=1\) by the deletion rule. Thus the dimension gain is between zero and two. For a gain of one, \eqref{epsilon} gives the assertion unless the target is a staircase or the source is one. A staircase already has the most sizes possible at its area, so cannot be the source. Reverse a move into a staircase and transpose if necessary. To lose just one size upwards from the staircase the recipient must be the largest part, since both original lengths disappear and only the increased one can be new. The only possible repeat is at the length just below the donor. There is no gap beneath that length, with zero counted as occupied. The smaller endpoint therefore has \(\eps=0\). Finally, for equal \(d\) neither endpoint can be a staircase, by uniqueness at the minimum area for that many sizes.
\end{proof}

This rules out an increase in support size at constant degree, a possibility suggested in \cite[\S8.4]{jumps}. Opposite strict changes of degree and dimension are possible with \(d\) fixed, as the next section illustrates.

\begin{thm}[Maxima at fixed area]\label{max}
Let \(T_s\le n<T_{s+1}\) and \(h=n-T_s\). For \(n\ge9\),
\begin{equation}\label{maxD}
 \max_{E(G_n)}|\Delta D|=4s-8+\one_{h\ge3}.
\end{equation}
In particular the maximum absolute degree jump is \(4\sqrt{2n}+O(1)\), since \(s=\sqrt{2n}+O(1)\). At \(n=2,\ldots,8\) the values are \(0,1,2,2,4,4,5\), respectively. The maximum of \(|\Delta\delta|\) is zero at \(2,3\), two at \(11\) and every \(n\ge14\), and one at all remaining areas \(n\ge2\).
\end{thm}
\begin{proof}
Suppose \(s\ge4\). By \eqref{recover}, edges changing \(d\) by zero, by one, or by two with both endpoint counts below \(s\), have absolute degree jump at most \(2,2s-1,4s-10\), respectively. We may therefore start at a vertex with \(s\) sizes and lose two. By transposition take an upwards move. Two singleton sizes \(a>b\) become \(a+1,b-1\), both already present, with zero allowed. Let \(p\) count the distinct occupied pairs among \((b,b+1),(a-1,a)\) before the move, counting a coincident pair once, and \(v\) the newly repeated positive sizes afterwards. The two new row lengths \(a+1,b-1\) are distinct. A zero is never counted in \(v\). The degree loss is
\begin{equation}\label{cost}
                       4s-6-p-v.
\end{equation}
Indeed, among adjacent occupied pairs, counting the virtual zero, the two exterior pairs and the \(p\) interior pairs disappear. Since \(d\) drops by two, the gap count in \eqref{degree} grows by \(p\). The repeat count grows by \(v\).

Order the sizes increasingly, with \(b\) in position \(j\). For the occupied sizes \(x_1<\cdots<x_s\), the two contributions to the excess are
\[
 h=\sum_{k=1}^s(x_k-k)+\sum_{k=1}^s (m_{x_k}-1)x_k .
\] A gap just above \(b\) costs at least \(s-j\), one unit for each larger size. If \(p=v=0\), this gap is present and \(a+1\) was already repeated. The extra copy costs at least \(j+2\), since \(a+1\) is at least the \((j+2)\)nd size. This requires \(h\ge(s-j)+(j+2)=s+2\), whereas \(h\le s\).

For \(h\le2\) we show that \(p+v\ge2\). The size \(a+1\ge3\) cannot already be repeated, so \(v\ge1\). Equality \(p+v=1\) would force \(p=0,v=1\), hence a gap just above \(b\). If \(b=1\) the gap alone costs at least \(s-1\ge3\). Otherwise the gap costs at least two, as \(a,a+1\) both lie above it. The size \(b-1\) must already be repeated to avoid a second new repeat. Its extra copy costs at least one more unit. Both cases exceed the budget.

To attain the bound, start with the staircase. Insert an extra \(3\) if \(h\ge3\), add the remaining excess to the largest row and use \((a,b)=(2,1)\). The original \(3\) stays in place because \(s\ge4\). Here \(p=1\) and \(v=\one_{h<3}\), as required.

For dimension, the universal bound and the edges
\((m,m,m-2,1)\to(m,m,m-1)\) of area \(3m-1\), \(m\ge4\), are in \cite[Theorem 1.1]{omega}, in connection with \cite[Problem 8.4]{layers}. Indeed the two partitions have \((d,\eps)=(3,1)\) and \((2,0)\), respectively. The repeated \(m\) lies above a gap only in the first. Thus \eqref{epsilon} gives dimensions four and two. This covers \(11\) and \(14\). At \(15\) and \(16\) use
\[
 (4,4,4,3)\to(5,4,4,2),\qquad (5,5,3,2,1)\to(5,5,3,3).
\]
For \(n\ge17\) prepend the same part \(n-11\) to \((3,3,3,2)\) and \((4,3,2,2)\). The added part is isolated and occurs once, so the difference is unchanged.

For Table~\ref{small} recursively list partitions of \(n+1\), choosing each next part from one to the smaller of the remainder and the previous part, initially \(n+1\). For each unordered pair of distinct occupied sizes, shorten one or the other, dropping a zero and sorting. Apply \eqref{degree} and \eqref{epsilon} to the two outputs. Each edge occurs once since its union recovers the upper partition and the two omitted cells. This verifies \eqref{maxD} at \(9\). At \(8\) the maximum is \(5\), whereas the formula gives \(4\). Thus the starting point \(9\) is sharp.
\end{proof}

\begin{table}[htbp]\centering
\caption{Maximum absolute changes at small areas.}\label{small}\smallskip
\begin{tabular}{@{}l*{15}{r}@{}}\toprule
 \(n\)&2&3&4&5&6&7&8&9&10&11&12&13&14&15&16\\\midrule
 \(D\)&0&1&2&2&4&4&5&5&8&8&8&9&9&12&12\\
 \(\delta\)&0&0&1&1&1&1&1&1&1&2&1&1&2&2&2\\\bottomrule
\end{tabular}
\end{table}

\section{Which normalised triples occur?}\label{types}
The maximum degree jump grows with \(n\). Subtracting the term \((r+s-2)(s-r)\) in \eqref{recover} leaves a quantity bounded by two. Define the \emph{normalised triple}
\begin{equation}\label{normal}
              (a,b,c)=(\Delta d,\Delta K_2,\Delta\delta).
\end{equation}
For \((2,1)\to(3)\), \eqref{raw} is \((-1,-1,0)\), whereas \eqref{normal} is \((-1,0,0)\). The rank is two. In particular a zero in the middle of \eqref{normal} can conceal a non-zero degree jump.

\begin{thm}\label{classification}
For \(n\ge31\) the directed triples \eqref{normal} are exactly those in Table~\ref{list} and their simultaneous negatives. There are \(61\) permanent triples and six additional ones at triangular areas. The least \(N\) for which this description holds at every \(n\ge N\) is \(31\).
\end{thm}
\begin{table}[htbp]\centering
\caption{Normalised triples, up to simultaneous sign. The middle coordinate \(b\) takes every integer in its interval.}\label{list}\smallskip
\begin{tabular}{@{}cccl@{}}\toprule
 \(a\)&\(b\)&\(c\)&Area\\\midrule
 0&\([-2,2]\)&0&all\\
 0&\([-1,2]\)&1&all\\
 1&\([-2,2]\)&0 or 1&all\\
 1&\([-1,2]\)&2&all\\
 2&\([-2,2]\)&1 or 2&all\\
 2&\([-2,0]\)&0&triangular only\\\bottomrule
\end{tabular}
\end{table}
\begin{table}[!t]\centering
\caption{Representatives for the permanent triples. Each digit denotes one part. The last column of each block gives the first area covered by the extra row.}\label{witness}
\smallskip\small
\begin{tabular}{@{}rllr@{\qquad}rllr@{}}\toprule
\((a,b,c)\)&Source&Target&\(n_0\)&\((a,b,c)\)&Source&Target&\(n_0\)\\\midrule
\((0,0,0)\)&11&2&6&\((1,1,1)\)&1111&211&8\\
\((0,0,1)\)&42221&4322&17&\((1,1,2)\)&443&4421&17\\
\((0,1,-1)\)&54322&533221&23&\((1,2,0)\)&4441&44311&19\\
\((0,1,0)\)&32&311&10&\((1,2,1)\)&22221&32211&14\\
\((0,1,1)\)&2221&322&12&\((1,2,2)\)&33332&43322&20\\
\((0,2,0)\)&32221&42211&16&\((2,-2,1)\)&553311&543321&25\\
\((0,2,1)\)&33321&43311&18&\((2,-2,2)\)&7755311&7754321&38\\
\((1,-2,0)\)&53311&5431&20&\((2,-1,1)\)&4422&43221&18\\
\((1,-2,1)\)&642211&64321&24&\((2,-1,2)\)&664411&664321&30\\
\((1,-1,0)\)&3311&3221&13&\((2,0,1)\)&44111&43211&17\\
\((1,-1,1)\)&422111&43211&17&\((2,0,2)\)&5533&55321&23\\
\((1,-1,2)\)&665311&664321&30&\((2,1,1)\)&2222&3221&13\\
\((1,0,0)\)&22&211&8&\((2,1,2)\)&552222&553221&25\\
\((1,0,1)\)&31111&3211&12&\((2,2,1)\)&444&4431&18\\
\((1,0,2)\)&55411&55321&23&\((2,2,2)\)&66633&665331&32\\
\((1,1,0)\)&222&2211&10&&&&\\
\bottomrule\end{tabular}
\end{table}
\begin{proof}
Reverse if necessary so that \(a\ge0\), and \(c\ge0\) when \(a=0\). Proposition~\ref{signs} and \eqref{epsilon} give the indicated ranges of \(a,c\). For \(a=2,c=0\), \(\eps\) drops from \(1\) to \(-1\), so the target is a staircase. At the source \(H_2\ge2\), whence \(b\le0\). For a staircase with \(s\ge5\), reverse the upwards losses from the pairs of lengths \((2,1),(3,1),(4,2)\). The resulting source values of \(H_2\) are \(2,3,4\), giving all three possibilities.

It remains to exclude \(b=-2\) when \(c>a\ge0\). The source cannot be a staircase. It would already have the largest possible \(d\) and would be the only vertex with that value. Thus \(\eps\) rises from \(0\) to \(1\). In the boundary word the latter value means that \(\ww{0011}\) occurs, since a run of at least two holes just before a run of at least two particles represents a gap and a repeat at the same corner. The two depth-two marks in the common predecessor must be \(1\) for the addition producing the source and \(-1\) for the addition producing the target. For the source addition at \(i\) this gives \(\eta_{i-2}=1,\ \eta_{i+3}=0\).

Any occurrence of \(\ww{0011}\) destroyed by changing \(10\) to \(01\) would have to end at \(i\) or begin at \(i+1\), since the word contains no \(10\). The first alternative requires a hole at \(i-2\), the second a particle at \(i+3\). Both are impossible. Since the source avoids the word, the common predecessor does too. A new occurrence at the target must contain both changed sites. It cannot end at the new zero or start at the new one. The new \(01\) must therefore be its middle pair. Equivalently its depth-one mark is \(-1\). Since \(a\ge0\), the source mark at depth one is at most \(-1\), hence also \(-1\). This would create the same pattern at the source, a contradiction.

For sufficiency, Table~\ref{witness} supplies one example from every pair of opposite permanent triples, including the zero triple once. Each row is checked by \eqref{degree}--\eqref{epsilon}. No endpoint in the table is a staircase. If the example has area \(m\) and the larger of the two first parts is \(l\), set \(n_0=m+l+2\). For \(n\ge n_0\) prepend a row of length \(n-m\) to both partitions. This adds one to each of \(d,H_2\) and leaves \(\eps\) unchanged at each endpoint. Thus all permanent triples occur from \(38\) onwards.

For \(28\le n\le37\) use the enumeration of Table~\ref{small}, recording both directions by \eqref{normal}. The numbers of distinct triples in order are
\[
                65,\ 61,\ 59,\ 61,\ 61,\ 61,\ 61,\ 61,\ 67,\ 61.
\]
The triangular areas here are \(28,36\). Comparing the sets themselves, the only missing triples at both \(28\) and \(30\) are \(\pm(2,-2,2)\). The list is complete at \(29\) and throughout \(31\le n\le37\). Together with the upper bounds this proves the classification and the minimality of \(31\).
\end{proof}

For instance \((5,4,3,2,2)\to(5,3,3,2,2,1)\) increases degree and decreases dimension. We turn from the set of possible jumps to their frequencies.

\section{A uniformly chosen edge}\label{random}
\subsection{Conditioning and coefficient extraction}
We use the partition generating function
\(P(q)=\prod_{i\ge1}(1-q^i)^{-1}=\sum_{n\ge0}p(n)q^n\).
At \(q\in(0,1)\) assign probability \(q^{|\lambda|}/P(q)\) to each partition. The \(m_i\) are then independent with probabilities \((1-q^i)q^{im}\) at \(m\ge0\). Conditioning on area gives the uniform measure on partitions of that area. Randomising the area in this way goes back to Fristedt \cite{fris}.

The following coefficient estimate applies both to unrestricted partitions and to those satisfying the corner restriction. Its first correction will enter \eqref{asA}.
\begin{lem}[Coefficient transfer]\label{saddle}
Let \(G(q)\) be analytic in \(|q|<1\). Fix \(B>0\), \(g\ne0\) and a real \(\alpha\). For \(s=u+\ii y\), \(u\downarrow0\), suppose that uniformly on \(|y|\le\eta u\), with fixed \(\eta>0\),
\[
 G(\e^{-s})=g s^\alpha\e^{B/s}(1+b s+O(u^2)).
\]
Suppose also that on \(\eta u\le|y|\le\pi\) its modulus is \(O(u^{-K}\e^{(B-c)/u})\) for some \(c>0,K>0\). With \(u=\sqrt{B/n}\),
\begin{equation}\label{cauchy}
 [q^n]G(q)=\frac{g u^{\alpha+3/2}\e^{2B/u}}{2\sqrt{\pi B}}
 \left(1+\left(b-\frac{4(\alpha+1)^2-1}{16B}\right)u+O(u^2)\right).
\end{equation}
The power \(s^\alpha\) uses the branch positive on the positive axis. If only \(1+O(u)\) is known in the first expansion, the final parenthesis is \(1+O(u)\).
\end{lem}
\begin{proof}
Integrate \(G(\e^{-s})\e^{ns}\dd y/(2\pi)\) from \(-\pi\) to \(\pi\). The outer part is negligible to any algebraic order. Write \(y=u\lambda v\), \(\lambda=\sqrt{u/B}\). Then
\[
 ns+B/s-2B/u=-v^2/(1+\ii\lambda v).
\]
Its real part is at most \(-v^2/(1+\eta^2)\). In the product of \((1+\ii\lambda v)^\alpha\) and the exponential of this difference, the even terms up to degree two in \(\lambda\) are
\[
 \e^{-v^2}\left[1+\lambda^2\left\{
 -\frac{\alpha(\alpha-1)}2 v^2+(1-\alpha)v^4-\frac12v^6\right\}\right].
\]
For each fixed integer \(m\ge0\), throughout \(|\lambda v|\le\eta\),
\[
 \left|\partial_\lambda^m\left[(1+\ii\lambda v)^\alpha
              \exp\{-v^2/(1+\ii\lambda v)\}\right]\right|
 \le C_{m,\alpha,\eta}(1+|v|^{3m})\e^{-v^2/(1+\eta^2)}.
\]
Each derivative introduces at most three powers of \(v\), and \(1\le|1+\ii\lambda v|\le\sqrt{1+\eta^2}\). Taylor's formula through degree three therefore has integrated remainder \(O(\lambda^4)\) on the whole central interval. Extending the polynomial terms times the Gaussian beyond \(|v|=\eta/\lambda\) costs less than any power of \(u\). Odd terms integrate to zero. The normalised moments of orders two, four and six are \(1/2,3/4,15/8\). The factor \(bs=bu(1+\ii\lambda v)\) contributes \(bu\) to first order, since the term linear in \(\lambda\) is odd. Together with \(\dd y=u\lambda\dd v\) this gives \eqref{cauchy}. The weaker assertion follows by integrating the uniform \(O(u)\) in modulus and expanding the leading term to first order.
\end{proof}

For \(\Re s>0\) the eta transformation \cite[23.18.5, 27.14]{dlmf} reads
\begin{equation}\label{eta}
 P(\e^{-s})=\sqrt{\frac{s}{2\pi}}\e^{C/s-s/24}P(\e^{-4\pi^2/s}),
\end{equation}
with the positive square root for real \(s>0\). On any fixed sector as above the last factor is \(1+O(\e^{-c/u})\). The contribution of \((1-q^m)^{-1}\) to the logarithm below is \(\sum_{j\ge1}\e^{-jmu}(1-\cos(jmy))/j\). Every term is non-negative. Keeping \(j=1\) for each \(m\) gives, for \(u\le|y|\le\pi\),
\begin{align}
 \log\frac{P(\e^{-u})}{|P(\e^{-u-\ii y})|}
 &\ge\sum_{m\ge1}\e^{-mu}(1-\cos my)\nonumber\\
 &=\frac{\sinh u}{2}\frac{1-\cos y}{(\cosh u-1)(\cosh u-\cos y)}
 \ \ge\ \frac{0.49}{u}\quad (u\le1/130).\label{ordinaryarc}
\end{align}
The fraction is smallest at \(|y|=u\). There use \(\sinh u\ge u\), \(1-\cos u\ge0.499u^2\), \(\cosh u-1\le0.501u^2\), \(\cosh u-\cos u\le1.001u^2\), directly from the series. Also \(\log P(\e^{-u})\le C/u\) by summing \(1/(j(\e^{ju}-1))\).
Thus if \(R\) is rational with poles only on the unit circle and
\(R(\e^{-s})=c_0s^{-m}(1+c_1s+O(s^2))\), \(c_0\ne0\), the outer bound persists up to a power of \(1/u\). Dividing \eqref{cauchy} for \(PR\) by that for \(P\) gives, with \(t=\sqrt{C/n}\),
\begin{equation}\label{transfer}
 \frac{[q^n]P(q)R(q)}{p(n)}=
 c_0t^{-m}\left(1+\left(c_1+\frac{m(3-m)}{4C}\right)t+O(t^2)\right).
\end{equation}

In a partition of \(n+1\), each unordered pair of occupied sizes gives an edge at \(n\). Summing the products \(q^i q^j\) of the two independent occupancy probabilities for \(i<j\) and dividing by \(q\) yields
\begin{equation}\label{edges}
 \sum_{n\ge0}E(n)q^n=P(q)R_E(q),\qquad
 R_E(q)=\frac{q^2}{(1-q)(1-q^2)} .
\end{equation}
This counting series also occurs, with the index shifted by two, in \cite[Lemma 3.6 and Remark 3.8]{gutsch}. Lemma~\ref{saddle} and \eqref{transfer} give
\begin{equation}\label{Eas}
 p(n)=\frac{\e^{2\sqrt{Cn}}}{4\sqrt3\,n}(1+O(t)),\qquad
 E(n)=\frac{\e^{2\sqrt{Cn}}}{8C\sqrt3}(1+O(t)).
\end{equation}

\subsection{A joint law for several hook lengths}
A directed edge is an ordered pair of different extensions of its intersection \(\nu\vdash n-1\). Write \(d=d(\nu)\). There are \(d(d+1)\) ordered pairs over \(\nu\) and \(\binom{d+1}{2}\) unordered pairs. Consequently the two uniform edge measures give the same law for the intersection,
\[
 \PP(\nu)=\frac{d(d+1)}{2E(n)}=\frac{\binom{d+1}{2}}{E(n)}.
\]
Choosing a uniform vertex and then a uniform neighbour generally gives a different law, since the probability of a directed edge is then inversely proportional to the degree of its source. For the \emph{differences} of hook counts, the uniform directed law also agrees with the law obtained by orienting every unordered edge upwards. Indeed, transposition takes downwards edges bijectively to upwards edges while preserving the ordered endpoint statistics.

To pass to the edge measure we use the random shift described in \cite{bb}. At one site the depths share a single mixing parameter. The two sampled sites will have independent mixing parameters in the limit.

\begin{thm}[Joint marks]\label{law}
Fix distinct positive depths \(h_1,\ldots,h_k\). For a uniformly chosen directed edge, order the two addition sites according to the source and target they produce. As \(n\to\infty\), the vectors \((B_{h_j})_{j=1}^k\) at these two sites converge jointly to independent copies of a random vector defined as follows. Draw \(p\) uniformly on \([0,1]\). Given \(p\), draw \(2k\) independent Bernoulli variables with parameter \(p\) and take their differences in consecutive pairs. The limiting vector of changes \((\Delta K_{h_j})_j\) is the second copy minus the first.
\end{thm}
\begin{proof}
Set \(u=\sqrt{C/(n-1)}\). On the integer line use independent occupations with odds \(\e^{-ui}\) at \(i\in\mathbb Z\). There are almost surely only finitely many discrepancies from the occupied half-line \(i\le0\), by summability. The decreasing particle positions have a unique representation \(\lambda_j+1-j+c\) with eventual shift \(c\in\mathbb Z\), since their successive differences are at least one and eventually equal one. Moving the end of the occupied half-line from zero to \(c\) costs \(c(c+1)/2\) in the exponent, by summing the added indices or subtracting the removed ones. The remaining particle displacements sum to \(|\lambda|\). The weight relative to the half-line ending at zero is therefore
\[
       \e^{-u c(c+1)/2}\e^{-u|\lambda|}.
\]
In particular the charge \(c\) and the Boltzmann partition are independent. This is the integer-site version of \cite[\S 2, (2.2)--(2.5)]{bb}. In their notation use area parameter \(q=\e^{-u}\), charge parameter \(q^{1/2}\) and site \(i-1/2\), giving odds \(q^i\). Counts of words are unchanged by translation, so the charge may be left random when conditioning on \(|\lambda|\).

At \(x=ui\) set \(p=(1+\e^x)^{-1}\). The probability of \(10\) at the centre tends to \(p(1-p)\) on this scale. The \(2k\) flanking sites are distinct and disjoint from the centre. For each mark vector \(\alpha\), let \(N_\alpha\) count the centres of that type. Riemann summation gives
\[
 u\EE N_\alpha\ \longrightarrow\
 \int_{\mathbb R}p(1-p)\PP_p(\alpha)\dd x=\int_0^1\PP_p(\alpha)\dd p .
\]
Here \(\PP_p\) is the conditional law in the theorem. The centre probabilities are \(O(\e^{-|x|})\) uniformly for \(u\le1\), justifying both tails. Summing over the types gives limit one.

Split centres into residue classes modulo \(2\max h_j+2\). Within each class the indicators for a fixed type are independent. If \(S\) is their sum, then
\(\log\EE\e^{v(S-\EE S)}\le(\e^v-1-v)\EE S\)
for real \(v\), first for finite sums and then by convergence. Since \(\EE S=O(1/u)\), a deviation of size \(\epsilon/u\) in the full count has probability \(O(\e^{-c_\epsilon/u})\), by taking small fixed \(v\) of either sign and summing over the classes. The conditioning probability of area \(n-1\) is of order \(u^{3/2}\) by \eqref{eta} and \eqref{Eas}. Weighting the conditional law by \(d(d+1)/\EE[d(d+1)\mid |\lambda|=n-1]\) multiplies the probability of any event by at most \(2(n-1)\), since \(d(d+1)\le2(n-1)\) and the denominator is at least one. The exceptional probability is thus \(O(u^{-7/2}\exp(-c_\epsilon/u))\). In particular \(uN_\alpha\) has the same limit in probability under this law as under the independent occupations. Summing over the finitely many types and dividing by the total gives convergence of the empirical proportions. With \(N=\sum_\alpha N_\alpha=d(\nu)+1\), the conditional probability of the ordered types \(\alpha,\beta\) is
\[
 \frac{N_\alpha}{N}\,\frac{N_\beta-\one_{\alpha=\beta}}{N-1}.
\]
This differs from the product of the two empirical proportions by at most \(1/(N-1)\), the cost of sampling without replacement. Since \(uN\to1\) in probability under the edge law, this bounded expression converges in mean to the product of the two limiting masses. The last assertion follows from \eqref{mark}.
\end{proof}

\subsection{The limiting ranks}
The following elementary estimate suffices to discard exceptions in the limit. Its explicit constant will be useful again for the exact sign.
\begin{lem}\label{coarse}
For \(F(s)=\sum_{n\ge0} A_n\e^{-ns}\) and real \(u>0\),
\begin{equation}\label{boundA}
 F(u)\le\e^{C/u-1/(6u)+1},\qquad A_n\le(1-\e^{-u})\e^{nu}F(u).
\end{equation}
Moreover \(L_n\le U_2(n)\le X_n\le2n A_n\).
\end{lem}
\begin{proof}
For the unrestricted geometric multiplicities the forbidden event at \(i\ge1\) is \(m_i=0,\ m_{i+1}\ge2\). Its probability is \(v_i=\e^{-2u}w(iu)\), where
\[
                 w(v)=\e^{-2v}(1-\e^{-v}).
\]
Consecutive events are incompatible. The event at \(i\) is independent of all events through \(i-2\). Thus the probability \(Q_i\) of avoiding the first \(i\) events satisfies \(Q_i=Q_{i-1}-v_iQ_{i-2}\), \(Q_{-1}=Q_0=1\). For real \(u>0\) the event \(m_1=\cdots=m_{i+1}=0\) has positive probability and avoids all \(i\) events. Thus \(Q_i>0\). Appendix~\ref{sector} treats the complex ratios separately. With \(r_i=Q_i/Q_{i-1}\),
\begin{equation}\label{ratio}
 \frac{F(u)}{P(\e^{-u})}=\prod_{i\ge1}r_i,\qquad
 r_0=1,\quad r_i=1-\frac{v_i}{r_{i-1}}\le 1-v_i.
\end{equation}
The integral of \(w\) on the positive half-line is \(1/6\) and its total variation is \(8/27\). On \([(i-1)u,iu]\) the mean of \(w\) differs from \(w(iu)\) by at most its variation on that interval. Hence \(\sum_i w(iu)\ge 1/(6u)-8/27\). Multiplying by \(\e^{-2u}\) and using \((1-\e^{-2u})/(6u)\le1/3\) gives \(\sum_i v_i\ge1/(6u)-8/27-1/3>1/(6u)-1\). This proves the first bound. Adding a part \(1\) preserves admissibility and is injective, so summing the tail from \(n\) gives the second.

Every loss has rank two by Proposition~\ref{signs}. If \(\Delta\delta=\Delta d\), then a change in \(d\) gives rank three and no change in \(d\) gives rank at most one. If \(\eps\) changes, at least one endpoint is admissible, and \(D\le d(d+1)\le2n\). This proves the inequalities.
\end{proof}

At \(u=t\), \eqref{boundA} and \eqref{Eas} show that \(X_n/E(n)\) is exponentially small in \(\sqrt n\). For depths 1 and 2, the joint single-site law, in order \(-1,0,1\) on each axis, is
\begin{equation}\label{matrix}
 \int_0^1 v(p)v(p)^{\mathsf T}\dd p
 =\frac1{30}
 \begin{pmatrix}1&3&1\\3&14&3\\1&3&1\end{pmatrix},
 \qquad v(p)=
 \begin{pmatrix}p(1-p)\\1-2p(1-p)\\p(1-p)\end{pmatrix}.
\end{equation}
Thus two depths suffice for the limiting ranks, despite the three coordinates in \eqref{raw}. The marks at depth one agree with limiting probability \(1/2\), and both marks agree with probability \(236/900\), the sum of the squares of the entries. Outside \(X_n\), agreement of both gives rank zero, agreement only at depth one gives rank one by \eqref{recover}, and disagreement at depth one gives rank three. Subtraction proves \eqref{limits}. To quantify the exceptional set we now count marked moves on admissible diagrams.

\section{The exceptional edges}\label{avoid}
\subsection{A restriction at a convex corner}
A forbidden corner consists of at least two consecutive equal rows followed by a drop of at least two. Measure the final drop to zero. This is precisely type \((2^+,2^+)\) in Blecher, Brennan, Knopfmacher and Mansour \cite[\S5]{corners}. In the language of successive differences \cite[p.~3]{yz}, extended here by a terminal zero part, we exclude \((0,j)\) for every \(j\ge2\). Thus parts of size one may be repeated.

Let \(H(q,y)\) count admissible diagrams by area and largest part, the latter taken to be zero for the empty diagram. Setting both lower bounds to two and the corner marker to zero in \cite[\S5, (5)]{corners} gives
\begin{equation}\label{blecher}
 H(q,y)=\frac{H(q,qy)}{1-qy}
        -\frac{q^4 y^2 H(q,q^2y)}{1-q^2 y}.
\end{equation}
Indeed, if \(S_i\) counts diagrams with largest part at most \(i\), then
\([y^i]H=q^i S_i-q^{2i}S_{i-2}\) for \(i\ge1\), taking \(S_{-1}=0\). Appending a largest part \(i\) fails precisely when there was a single \(i\) above a gap. For \(i=1\) this is impossible because the virtual zero is occupied. Summing gives \eqref{blecher}. We need both a coefficient estimate for \(H(\e^{-s},1)=F(s)\) and the effect of prescribing two local moves.

For \(v\ge0\), put \(x=\e^{-v}\),
\[
 w=w(v)=x^2(1-x),\qquad D_*(v)=\sqrt{1-4w(v)},\qquad z(v)=(1+D_*(v))/2 .
\]
With primes denoting derivatives in \(v\), define
\begin{equation}\label{constants}
\begin{aligned}
 \log A &=\int_0^\infty \left(\frac1{D_*}-1\right)\dd v,\\
 b_*&=\frac1{24}+\int_0^\infty
       \left(\frac{(w')^2}{2D_*^5}-\frac{2w}{D_*^3}\right)\dd v,\qquad
 \kappa=b_*-\frac1{2C_*}.
\end{aligned}
\end{equation}
The bound \(w\le4/27\) ensures convergence. Also
\begin{equation}\label{Cint}
                     C_*=C+\int_0^\infty\log z(v)\dd v .
\end{equation}
Integration of the binomial series gives
\(-\log z=\sum_{j\ge1}\binom{2j}{j}w^j/(2j)\). The integral of \(w^j\) is \(\mathrm B(2j,j+1)\), yielding \eqref{Cseries}. Clearly \(C_*<C\). For \(0<x<1\), \(z>1-x\) since \(z(1-z)=x^2(1-x)\) and \(z\ge1/2\), with the comparison for \(x\le1/2\) following from \(x^2(1-x)<x(1-x)\). Thus \eqref{Cint} is positive by \(-\int_0^\infty\log(1-\e^{-v})\dd v=C\).

\subsection{Two four-site tests}\label{windows}
Away from staircases, an edge in \(X_n\) has one admissible and one inadmissible endpoint. Orient it from the former to the latter. Then \(\Delta\delta=\Delta d+1\), so the losses \(L_n\) have \(\Delta d=-1\). Among these edges, rank two occurs precisely for losses and for the cases \(\Delta d=0,\Delta K_2\ne0\). This uses the degree sign rule, including the case of equal support sizes.

Represent the lengthening of a row and the shortening of another by separate tests on four successive positive sizes. The ordered multiplicities \(m=(m_1,m_2,m_3,m_4)\) here refer to positions in the window, in increasing order of size. A plus test moves one part from position \(2\) to \(3\), a minus test from \(3\) to \(2\). In either test the position from which the part moves must be occupied. We call it the donor of the test. In the plus test this is the length of the row that receives the cell in the original transfer. The record \(\alpha=(a,b,f)\) gives the changes in \(d,K_2\) and a flag indicating whether the test creates a forbidden corner. It suffices to cap the initial multiplicities at three, since decreasing a larger multiplicity still leaves a repeat. To compute the changes, subtract the values before the test from those afterwards for
\[
 d_{\rm loc}=\sum_{j=2}^3\one_{m_j>0},\quad
 K_{\rm loc}=d_{\rm loc}+\sum_{j=2}^4
       \bigl(\one_{m_j\ge2}+\one_{m_j>0,\,m_{j-1}=0}\bigr).
\]
In particular, for a word initially allowed, the new flag is given by
\begin{equation}\label{flags}
\begin{array}{c|l}
 + &m_2=1,\ m_3>0,\\
 - &(m_1=0,\ m_2>0)\ \text{or}\ (m_3=1,\ m_4\ge2).
\end{array}
\end{equation}
For the plus test only the repeat at position three can acquire a gap. For the minus test a repeat can appear at position two or a repeat at position four can lose its supporting neighbour. The contribution at the first position never changes. If the windows are disjoint, the changes add and the flags combine by logical disjunction. This includes abutting windows. The fourth multiplicity on the left and the first on the right are both unchanged, so the term coupling the two sites is unchanged too.

To weight a test, use incoming and outgoing occupancy states \(a',b'\in\{0,1\}\) and the matrices
\begin{align}
 W_m(a',b';x)&=(1-x)x^m\one_{b'=\one_{m>0}}\one_{a'=1\ \mathrm{or}\ m<2}
       \quad(m\ge0),\nonumber\\
 W(x)&=\sum_{m\ge0}W_m(x)=
   \begin{pmatrix}1-x&x(1-x)\\1-x&x\end{pmatrix},\qquad
 \Pi(x)=\frac{W(x)-(1-z)I}{2z-1}.\label{W}
\end{align}
Let \(\widehat W_m=W_m\) for \(m<3\) and \(\widehat W_3=\sum_{m\ge3}W_m\). The latter has entry \(x^3\) at \((1,1)\) and zeros elsewhere. The eigenvalues of \(W\) are \(z,1-z\), so \(\Pi\) is the projection for \(z\). The frozen weight of a word is
\begin{equation}\label{trace}
 p_x(m)=z^{-4}\Tr\bigl(\Pi(x)\widehat W_{m_1}(x)\cdots\widehat W_{m_4}(x)\bigr).
\end{equation}
For \(0<x<1\), \(z>\max(x,1-x)\). Indeed \(z\ge1/2\) and \(z(1-z)=x^2(1-x)<x(1-x)\). Thus the diagonal entries \(z-x,z+x-1\) of \(W-(1-z)I\) are positive, as are both off-diagonal entries and \(2z-1\). Each capped matrix is non-negative. The weights are therefore non-negative, including at the endpoints by continuity, and sum to one since \(\Tr(\Pi W^4)=z^4\). The justification for freezing all four arguments at \(x\) is given in Appendix~\ref{sector}.

Let \(\mathcal W^\pm_\alpha\) consist of the allowed capped words that give record \(\alpha\) in the indicated test. Define
\[
 I^\pm_\alpha=\int_0^\infty\sum_{m\in\mathcal W^\pm_\alpha}p_{\e^{-v}}(m)\dd v.
\]
The donor makes each summand \(O(\e^{-v})\). In the next sums take one plus record \(\alpha=(a,b,f)\) and one minus record \(\beta=(c,d',g)\), always requiring \(f\lor g\). Set
\begin{equation}\label{Jdef}
\begin{aligned}
 J_X&=\sum_{f\lor g} I^+_\alpha I^-_\beta,\\
 J_L&=\sum_{f\lor g} I^+_\alpha I^-_\beta\one_{a+c=-1},\\
 J_2^*&=J_L+\sum_{f\lor g} I^+_\alpha I^-_\beta
                  \one_{a+c=0,\,b+d'\ne0}.
\end{aligned}
\end{equation}
All three sums are positive. For example, \((1,1,1,1)\) with a plus creates a forbidden corner and loses one size, while \((1,1,2,1)\) with a minus preserves the number of sizes. Both words have a positive path through the occupied state for \(0<x<1\), hence positive weights by \eqref{trace}. Their product contributes to \(J_L\), and \(J_X,J_2^*\ge J_L\). The plus window can lie on either side of the minus window.

\begin{lem}\label{aux}
For each pair \((Y_n,J)\) in Theorem~\ref{rare}, let \(Y_n^\circ\) count pairs of tests satisfying the conditions defining \(J\) in \eqref{Jdef}. Count each choice of a plus and a minus window once on each admissible diagram of \(n\). Require disjoint windows of four positive sizes. Then
\[
                  Y_n=Y_n^\circ+O(\sqrt n A_n+n).
\]
\end{lem}
\begin{proof}
Each admissible source has at most \(d+1\) choices for the lengthened row and \(d\) for the shortened row. A window meeting size zero or using the virtual row restricts one choice to a bounded list. For each remaining choice of one window, at most seven starts of the other window give an intersection. Together these cases cost \(O(d+1)\) per source. For the remaining choices the affected lengths belong to disjoint intervals. In particular neither an exchange that leaves the diagram unchanged nor a demand for two copies of a single part can arise. If the removed and inserted cells lie in columns \(a\) and \(b\), respectively, the original row lengths were \(a\) and \(b-1\). Thus each choice gives a distinct neighbour. Each flagged pair leads out of the admissible class. Except for staircases the initial orientation is forced and the rank conditions are exactly those in \eqref{Jdef}. There is at most one staircase per area. Its incident edges and any tests starting there cost \(O(n)\) by the degree bound and the bound on choices. In particular there is no division by two in \eqref{Jdef}.
\end{proof}

\subsection{From weighted tests to one area}
We summarise the estimates near the positive axis. The first uses a contracting scalar recurrence. The second keeps track of the distributions on both sides of each prescribed word. Kane and Rhoades \cite{kr} use products of varying matrices for partitions without runs of occupied sizes. For finer asymptotics of that problem see \cite{bkpr}. Here the exclusion involves a missing size and the multiplicity just above it.
\begin{lem}\label{sectorlemma}
Write \(F_Y(s)=\sum_{n\ge0}Y_n^\circ\e^{-ns}\). With \(\eta=1/16\), uniformly for \(s=u+\ii y,\ |y|\le\eta u,\ u\downarrow0\),
\begin{align}
 F(s)&=A\sqrt{s/(2\pi)}\exp(C_*/s)
                   \bigl(1+b_*s+O(u^2)\bigr),\label{sectorF}\\
 F_Y(s)&=F(s)\bigl(J/s^2+O(u^{-1})\bigr).\label{sectorY}
\end{align}
\end{lem}
The proof is in Appendix~\ref{sector}. For coefficient extraction we still need control up to the ends of the circle. An independent-summand local limit theorem such as those studied in \cite{dm} cannot be applied directly to the restricted multiplicities. We give the conditional argument, including the prescribed sites.

\begin{lem}\label{sines}
For the \(\eta\) of Lemma~\ref{sectorlemma} there is a constant \(c>0\) such that, uniformly for \(\eta u\le |y|\le\pi\) as \(u\downarrow0\),
\[
             |F(u+\ii y)|+u^2|F_Y(u+\ii y)|=O(F(u)\e^{-c/u}).
\]
\end{lem}
\begin{proof}
Use the probability proportional to \(\e^{-u|\lambda|}\) on admissible partitions. Either prescribe no letters or fix feasible capped letters on two disjoint windows. Conditional on the entire occupancy sequence, each unprescribed occupied size \(k\) whose preceding size is occupied has an independent geometric excess over one. For \(1\le ku\le2\) its characteristic function has modulus
\[
 \left(1+\frac{4\e^{-ku}}{(1-\e^{-ku})^2}\sin^2(ky/2)\right)^{-1/2}
 \le\exp(-c_1\sin^2(ky/2)).
\]
The constant \(c_1>0\) can be chosen uniformly since \(ku\in[1,2]\). Bound all other factors by one. Taking the modulus before averaging over occupancies bounds the conditional characteristic function, given the pinned letters alone, by
\[
 \EE\left[\exp\left(-c_1\sum_{1\le ku\le2}^{\prime}
 I_{k-1}I_k\sin^2(ky/2)\right)\,\middle|\,\text{pinned letters}\right],
\]
where the prime omits prescribed sites. The geometric excesses have been averaged out, and the occupancies in this expectation are random.

For the second averaging step we may therefore evaluate this expectation under the original law of the multiplicities, still conditional on the same pinned letters. We retain only one class of separated pairs.

Discard every pair \((k-1,k)\) meeting a prescribed site or its immediate neighbours. Split the remaining indices into three residue classes modulo three. Within a class, condition on all multiplicities outside the pairs. The pairs are now independent, as each constraint is between neighbours and there is a separating site. In each pair the choice of one copy at each site is compatible with every feasible exterior. Indeed a singleton needs no support on its left and supports every multiplicity on its right. Its two-site weight is at least \(\e^{-4}\), and the sum of possible weights is at most \((1-\e^{-1/2})^{-2}\) for \(u<1/2\). Hence the conditional probability of both sites being occupied is at least \(p_0=\e^{-4}(1-\e^{-1/2})^2>0\), uniformly. Averaging the previous modulus bound over this class gives at most
\(\exp(-c_2\sum_k\sin^2(ky/2))\)
with the sum over that class, since \(1-\e^{-c_1 x}\ge(1-\e^{-c_1})x\) on \([0,1]\).

For \(\eta\le|y|/u\le K\) the full sine sum times \(u\) is uniformly approximated by \(\int_1^2\sin^2(vy/(2u))\dd v\), whose minimum on this compact range is positive. For \(Ku\le|y|\le\pi\) the cosine sum is \(O(1/|y|)\) by a geometric progression, so take \(K\) large. Discarding the bounded number of pairs costs \(O(1)\). The largest of the three remaining sums is at least a third of their total. Choosing that class gives the bound \(\e^{-c/u}\), uniformly in the pinned words. For the marked series, weight each conditional estimate by the probability of its pinned words and sum over all pairs of starts. Their sum is \(F_Y(u)/F(u)=O(u^{-2})\) by \eqref{sectorY}. Absolute convergence also follows from the quadratic bound on choices in \(d+1\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rare}]
Lemmas~\ref{sectorlemma} and~\ref{sines} allow Lemma~\ref{saddle} with \(B=C_*\). For \(F\), \(\alpha=1/2\) and \(g=A/\sqrt{2\pi}\), giving \eqref{asA} with the Gaussian correction \(-1/(2C_*)\). For \(F_Y\), \(\alpha=-3/2\) and \(g=AJ/\sqrt{2\pi}\), giving \eqref{asY} first for \(Y_n^\circ\). Lemma~\ref{aux} and \eqref{asA} show that the discarded terms are of the same order as the allowed error. Indeed \(\sqrt n A_n+n=O(n^{-1/2}\e^{2\sqrt{C_*n}})\). The reciprocal of the final factor in \eqref{Eas} is \(1+O(n^{-1/2})\). Division thus preserves the relative error in \eqref{asShare}.
\end{proof}

\begin{table}[htbp]\centering
\caption{The constants in \eqref{Jdef}, \eqref{asY} and \eqref{asShare}, rounded to 15 decimals.}\label{numbers}
\smallskip
\begin{tabular}{@{}lrrr@{}}\toprule
 \(Y_n\)& \(J\)&Multiplier of \(\e^{2\sqrt{C_*n}}\)&Multiplier of \(\e^{-\gamma\sqrt n}\)\\\midrule
 \(X_n\)&0.451049832259541&0.070207593594014&1.600232907019549\\
 \(U_2(n)\)&0.356583014007180&0.055503479969236&1.265083882727532\\
 \(L_n\)&0.301886552562038&0.046989771147011&1.071031981491754\\\bottomrule
\end{tabular}
\end{table}
The corresponding global constants are
\[
\begin{aligned}
 C_*&=1.4429777066988485\ldots,& A&=1.6614383809248461\ldots,\\
 \kappa&=-1.0078043172226178\ldots,& \gamma&=0.1626195195534878\ldots .
\end{aligned}
\]
Appendix~\ref{numerical} gives rigorous error bounds for Table~\ref{numbers}. The limiting fraction of losses among edges of rank two is \(J_L/J_2^*\approx0.8466094589574565\). On the remaining edges of rank two, only degree and dimension change. The sign proofs use no rounded values.

\section{When rank three becomes a majority}\label{majority}
\subsection{Two deletions of equal mark}
Mark each deletion from the union by its effect on \(d\). The two marks agree exactly when the edge preserves \(d\). The union has area \(n+1\), giving the factor \(q\) in \eqref{equal}. For \(x=q^i\), the probabilities of an available deletion at \(i\) with mark \(+1,-1,0\) in the geometric model are
\begin{equation}\label{fg}
 f_+(x)=x^2(1-x/q),\qquad f_-(x)=x^2(1-x)/q,\qquad
 f_0(x)=x-f_+(x)-f_-(x).
\end{equation}
A repeat above a gap gains a size. A singleton above an occupied size loses one. This includes \(i=1\) by virtual occupancy. Given occupancy at \(i\), the deletion probabilities at \(i+1\) become
\[
                  (g_+,g_0,g_-)=(0,q^2x^2,qx(1-qx)).
\]
The outcome then depends only on \(m_{i+1}\), independently of the mark at \(i\).

For a polynomial \(f(x)\) with zero constant term set \(\mathcal Sf=\sum_{i\ge1}f(q^i)\), so \(\mathcal S(x^j)=q^j/(1-q^j)\) for \(j>0\). The equal-mark rule gives
\begin{equation}\label{equal}
 \frac{q\sum_{n\ge0}J_0(n)q^n}{P(q)}
  =\sum_{\sigma\in\{+,0,-\}}\left(
  \frac{(\mathcal S f_\sigma)^2-\mathcal S(f_\sigma^2)}2+
  \mathcal S\big[f_\sigma(x)(g_\sigma(x)-f_\sigma(qx))\big]\right).
\end{equation}
Indeed, the first term counts unordered pairs of different sizes as if independent. Only consecutive sizes require the correction, which uses the joint weight \(f_\sigma g_\sigma\). These identities for real \(q\) give analytic identities in the unit disc by continuation.

\begin{prop}\label{rational}
Define \(R\) by \(\sum_{n\ge0}M_n q^n=P(q)R(q)\). Then
\begin{equation}\label{Rat}
\begin{aligned}
 R(q)&=\frac{N_0(q)}{(1-q)D_0(q)},\\
 N_0(q)&=q^2\bigl(-1+5q^2+5q^3+3q^4-4q^5-2q^6\\
       &\hspace{35mm}{}+q^8+3q^9-q^{10}-4q^{11}+q^{12}\bigr),\\
 D_0(q)&=(1+q)^2(1+q^2)(1-q+q^2)(1+q+q^2)^2
                  (1+q+q^2+q^3+q^4).
\end{aligned}
\end{equation}
On the circle \(|q|=\e^{-u}\), \(0<u\le1/130\), one has \(|R(q)|<42/u^2\).
\end{prop}
\begin{proof}
Substitute \eqref{fg} into \eqref{equal}, replace the powers \(x^j\), \(1\le j\le6\), by their geometric sums and subtract twice the result from \(qR_E\). Clearing the denominator \((1-q)D_0\) gives \(qN_0\). An alternative algebraic check is to assign a pair of deletion marks \(\sigma,\rho\) the weights \((\sigma-\rho)^2\) and \(\one_{|\sigma-\rho|=2}\). For either symmetric weight \(w_{\sigma\rho}\), the corresponding factor is
\[
 \frac1q\sum_{\sigma,\rho}w_{\sigma\rho}
 \left(\frac{(\mathcal S f_\sigma)(\mathcal S f_\rho)-\mathcal S(f_\sigma f_\rho)}2
       +\mathcal S\big[f_\sigma(x)(g_\rho(x)-f_\rho(qx))\big]\right).
\]
Symmetry permits halving the ordered independent sum. In the correction the lower size comes first, so each adjacent pair occurs once. The two factors are
\[
 R_Q=\frac{2q^3(1+2q-q^2+2q^3)}{(1-q^2)(1-q^4)(1+q+q^2)},\qquad
 R_{(2)}=(l_2-l_3)^2-l_4+2l_5-l_6
\]
with \(l_j=q^j/(1-q^j)\). Since the squared difference is \(0,1,4\), this gives \(R=-R_E+2R_Q-6R_{(2)}\), in agreement with \cite[Proposition 6]{sizes}.

To bound the modulus, use the original pair weights for \(qR\), namely \(-1\) on agreement and \(+1\) otherwise. With \(x=q^i\) the sums of moduli of the \(f\)'s and the \(g\)'s are at most \(9|x|\) and \(3|x|\), since \(|x/q|\le1\). Non-consecutive and consecutive pairs thus give
\[
 |qR|\le \frac{81}{2}\left(\sum_{k\ge1}\e^{-ku}\right)^2+
         27\sum_{k\ge1}\e^{-2ku}\le\frac{81}{2u^2}+\frac{27}{2u}.
\]
Since \(|q|^{-1}=\exp(u)\) and \(\exp(1/130)(81+27/130)/2<42\), this gives \(|R|<42/u^2\).
\end{proof}

Since \(N_0(1)=6,\ D_0(1)=360\), we have \(R(\e^{-t})=1/(60t)+O(1)\). Equations \eqref{transfer} and \eqref{edges} now give
\[
 \frac{M_n}{2E(n)}=
 \frac{(60t)^{-1}(1+O(t))}{2(2t^2)^{-1}(1+O(t))}
 =\frac{t}{60}+O(t^2).
\]
By \eqref{balance} and Lemma~\ref{coarse}, this proves the expansion in Theorem~\ref{ranks}. It does not by itself specify the first positive value.

\subsection{An exact test on three ranges}\label{finite}
The following estimate makes the range of finite computation explicit. Its variable \(\tau\) absorbs the linear term in the eta transformation.
\begin{lem}\label{tail}
For \(n\ge27800\), equivalently \(\tau=\sqrt{C/(n-1/24)}\le1/130\) at integer \(n\), one has
\begin{equation}\label{both}
             M_n>\frac{\tau\e^{2C/\tau}}{2000}>4nA_n .
\end{equation}
\end{lem}
Appendix~\ref{explicit} proves this lemma without using the refined asymptotics. Since \(2L_n\le4nA_n\), it suffices to check \(M_n-4nA_n\) below \(27800\) and compute the exact loss where this bound fails.

\paragraph{Unmarked coefficients.}
Use integer coefficients truncated after \(N=27799\) for the majority test and \(N=70000\) for Theorem~\ref{peak}, with missing negative subscripts zero. Start with \(p(0)=1\) and apply Euler's recurrence \cite[27.14.6]{dlmf}
\[
 p(n)=\sum_{j\ge1}(-1)^{j+1}\left\{p(n-j(3j-1)/2)+p(n-j(3j+1)/2)\right\}.
\]
For \(P(q)V(q)/B(q)\), with \(V,B\) polynomials and \(B(0)=1\), calculate
\(c_n=\sum_{j\ge0}V_jp(n-j)-\sum_{j\ge1}B_j c_{n-j}\)
in increasing order. Use \eqref{edges} and \eqref{Rat} for \(E,M\). To find \(A_n\), refine \(S_i\) from \eqref{blecher} by \(O_i\), the subseries with \(i\) present. Start at \(S_0=O_0=1\), and for \(1\le i\le N\) use
\begin{equation}\label{positive}
 O_i=q^i S_{i-1}+\frac{q^{2i}}{1-q^i}O_{i-1},\qquad
 S_i=S_{i-1}+O_i,\qquad A_n=[q^n]S_N .
\end{equation}
A singleton is allowed without restriction, whereas a repeat requires the previous size. The equivalent recursion \((1-q^i)S_i=S_{i-1}-q^{2i}S_{i-2}\) gives a separate check.

\paragraph{Exact losses.}
Take \(N_{\rm up}=4301\) for Table~\ref{checks} and \(17301\) for Theorem~\ref{peak}, so that losses are computed through \(N_{\rm up}-1\). Process sizes \(i=N_{\rm up},N_{\rm up}-1,\ldots,1\) of the upper partition. At each step aggregate identical states by addition of polynomials modulo \(q^{N_{\rm up}+1}\). Here \(H\) denotes the endpoint with more distinct sizes and \(L\) the one with fewer. The state consists of the set of labels already used from \(\{H,L\}\), the label at \(i+1\) (possibly empty), the two previous endpoint multiplicities capped at two, the difference \(a=d_H-d_L\) accumulated so far and the two flags \(e_H,e_L\). Start with weight one, no labels, zero multiplicities, \(a=0\) and both flags \(-1\).

\begin{enumerate}
\item Choose an upper multiplicity \(m\ge0\), multiplying the weight by \(q^{im}\). Choose the empty label or, if \(m>0\), one unused label \(Z\). This designates the size shortened to obtain endpoint \(Z\). Denote the label by \(z_i\).
\item For each \(Z=H,L\) form
\[
 x_Z=\min\{2,m+\one_{z_{i+1}=Z}-\one_{z_i=Z}\}.
\]
Add \(\one_{x_H>0}-\one_{x_L>0}\) to \(a\). Write \(w_Z\) for the previous capped value. If \(x_Z=2\) or if \(w_Z>0\) and \(x_Z=0\), replace \(e_Z\) by \(\max(e_Z,0)\). Set it to one when \(w_Z=2,\ x_Z=0\). Store \(x_Z\), the new label and the enlarged used set.
\item After processing size one, discard any part shortened to zero. Require both labels, \(a>0\) and \(a+e_H-e_L=0\). Sum the resulting polynomials. The coefficient of \(q^{n+1}\) is \(L_n\).
\end{enumerate}

Indeed a repeat is detected at its own position and a gap when processing the size just below it. Below size one the virtual zero introduces no gap. Thus the flags end at the exact values of \(\eps\), including \(-1\) for staircases. A flag one for \(H\) may be discarded, since it cannot satisfy the final test. The inequality \(a>0\) selects one orientation of each loss. For a fixed label \(z_i\), all multiplicities \(m\ge m_{\min}=2+\one_{z_i\ne\varnothing}\) give the same state. Sum their weights with the single factor \(q^{im_{\min}}/(1-q^i)\). To implement the latter update for an incoming coefficient array \(v\), put \(w_j=0\) for \(j<0\) and compute
\[
                w_j=v_{j-im_{\min}}+w_{j-i}\qquad(0\le j\le N_{\rm up}).
\]
Add this array once to the new state. All smaller allowed multiplicities use single shifts. For example, at \(n=3\) the two losses come from the upper diagrams \((3,1)\) and \((2,1,1)\).

\begin{table}[htbp]\centering
\caption{Exact sign checks. The last two rows overlap on \(3918\)--\(4300\).}\label{checks}\smallskip
\begin{tabular}{@{}llrrr@{}}\toprule
 Range&Quantity&Negative&Zero&Positive\\\midrule
 \(2\)--\(2127\)&\(M_n-2L_n\)&2126&0&0\\
 \(2128\)--\(3917\)&\(M_n-2L_n\)&0&0&1790\\
 \(3918\)--\(4300\)&\(M_n-2L_n\)&0&0&383\\
 \(3918\)--\(27799\)&\(M_n-4nA_n\)&0&0&23882\\\bottomrule
\end{tabular}
\end{table}

The last non-positive \(M_n\) occurs at \(15\), recovering the sharp threshold \(16\) for a change in \(d\). The last non-positive \(M_n-4nA_n\) occurs at \(3917\). Table~\ref{checks} reports the signs, with the two decisive values
\begin{equation}\label{integers}
\begin{aligned}
 M_{2127}-2L_{2127}&=-118896061978322604036331212032254149701686816,\\
 M_{2128}-2L_{2128}&=\phantom{-}47887458624198123684719094471516003989348043.
\end{aligned}
\end{equation}
As a check, scan the common predecessor in increasing order and mark two alternative additions, allowing one label at the virtual zero. For \(i\ge1\) the adjusted multiplicities are now \(m+\one_{z_{i-1}=Z}-\one_{z_i=Z}\). Test a gap at the current occupied size against the previous occupancy, initially one. Scan through size \(4300\), where the lower diagram of area at most \(4299\) has an empty site to receive a pending addition. This gives the same \(L_n\) at every area through \(4300\), now at coefficient \(q^{n-1}\).

\begin{proof}[Completion of the proof of Theorem~\ref{ranks}]
Section~\ref{random} gives the limits and Proposition~\ref{rational} yields the expansion above. By \eqref{balance} the exact signs suffice through \(3917\). From \(3918\) through \(27799\) apply \(M_n-2L_n\ge M_n-4nA_n\) and Table~\ref{checks}. Lemma~\ref{tail} covers every larger area.
\end{proof}

\paragraph{Mixed transitions.}\label{mixedtest}
An edge is \emph{mixed} if its transition rank is at least two \cite[\S5.3]{jumps}. By Proposition~\ref{signs} every change in the number of sizes changes the degree. Hence
\[
           2(U_2(n)+U_3(n))-E(n)\ge M_n>0\qquad(n\ge16).
\]
For \(n=2,\ldots,15\), the enumeration used for Table~\ref{small} gives the successive values of the left-hand side
\[
            -1,\ 2,\ 3,\ -5,\ 3,\ 4,\ 13,\ 3,\ 6,\ 10,\ 35,\ 27,\ 63,\ 46.
\]
Thus mixed edges form a strict majority at every \(n\ge2\) except \(2\) and \(5\). Their proportion tends to one half, and that of pure transitions (rank one) to \(107/450\), by \eqref{limits}.

\subsection{The maximum and the signs of successive differences}\label{monotone}
Put \(u_n=U_3(n)/E(n)\). We first find the rate at which this proportion decreases for large \(n\). To locate the last increase we then compare consecutive coefficients on a common circle, avoiding any dependence on an unspecified error constant.

\begin{cor}\label{decrease}
With \(t=\sqrt{C/n}\),
\[
 u_{n+1}-u_n=-\frac{t^3}{120C}-\frac{19t^4}{180C}+O(t^5).
\]
In particular \(u_n\) eventually decreases strictly.
\end{cor}
\begin{proof}
By \eqref{balance}, \eqref{Eas} and Lemma~\ref{coarse}, \(u_n-\tfrac12\) differs from \(M_n/(2E(n))\) by an exponentially small term in \(\sqrt n\). At the unshifted saddle \(t\) we retain the factor \(\e^{-s/24}\) from \eqref{eta}. Removing the leading poles in \eqref{Rat} and \eqref{edges} gives
\[
\begin{aligned}
 60s\e^{-s/24}R(\e^{-s})&=1+\tfrac{139}{24}s-\tfrac{351}{128}s^2
               -\tfrac{572701}{82944}s^3+O(s^4),\\
 2s^2\e^{-s/24}R_E(\e^{-s})&=1-\tfrac{13}{24}s-\tfrac{71}{1152}s^2
               +\tfrac{7163}{82944}s^3+O(s^4).
\end{aligned}
\]
For a term of total degree \(\alpha\) in \(s\), including the square root in \eqref{eta}, divide the central integral by its leading term as in Lemma~\ref{saddle}. The result is
\[
 \sum_{k=0}^3 G_k(\alpha)(t/C)^k+O(t^4),\qquad
 G_k(\alpha)=\frac{(-1)^k(2k-1)!!}{2^k}\binom{\alpha+k+1/2}{2k},
\]
where \((-1)!!=1\). Indeed, factor out \(\e^{-v^2}\) and expand
\(\sum_{j\ge0}(\ii\lambda v^3)^j(1+\ii\lambda v)^{\alpha-j}/j!\)
through degree seven in \(\lambda=\sqrt{t/C}\). Using the normalised moments \((2l-1)!!/2^l\) gives
\[
 G_k(\alpha)=(-1)^k\sum_{j=0}^{2k}
 \binom{\alpha-j}{2k-j}\frac{(2k+2j-1)!!}{2^{k+j}j!}.
\]
To sum this expression, use
\[
 \binom{\alpha-j}{2k-j}=(-1)^j\binom{2k-\alpha-1}{2k-j},\quad
 \frac{(2k+2j-1)!!}{2^{k+j}j!}
   =\frac{(2k-1)!!}{2^k}(-1)^j\binom{-k-1/2}{j}.
\]
Vandermonde's identity now gives the binomial factor
\(\binom{k-\alpha-3/2}{2k}=\binom{\alpha+k+1/2}{2k}\). Odd terms integrate to zero. With \(m=8\) and \(\eta=1\), the proof of Lemma~\ref{saddle} bounds the eighth derivative with respect to \(\lambda\) by a constant multiple of \((1+|v|^{24})\e^{-v^2/2}\). Thus the integrated remainder is \(O(\lambda^8)=O(t^4)\).

The analytic remainders in the two pole expansions are uniformly \(O(t^4)\) on \(|\Im s|\le t\) and multiply an integrable Gaussian majorant. The outer arcs and the error in replacing the transformed product by one are exponentially small after normalisation. To spell out the division, let \(p_j\) be the coefficients in either pole expansion above and put
\[
 S_\alpha(p)=\sum_{j+k\le3}p_jG_k(\alpha+j)t^{j+k}C^{-k}
 \qquad (j,k\ge0).
\]
Write \(p^M,p^E\) for the first and second lists. The leading powers of \(s\) after restoring the poles and square root are \(-1/2,-3/2\), respectively. Up to relative order two, the sole Gaussian correction is \(-139t^2/(48C)\) in the numerator. Expanding
\(\frac{t}{60}S_{-1/2}(p^M)/S_{-3/2}(p^E)\) now gives
\[
 u_n=\tfrac12+\frac{t}{60}+\frac{19t^2}{180}
        +\frac{36C-139}{2880C}t^3+\frac{181-446C}{4320C}t^4+O(t^5).
\]
Write \(t_n=t\). Since \(t_{n+1}=t-t^3/(2C)+O(t^5)\), the linear and quadratic terms give the stated difference. The cubic and quartic terms change by \(O(t^5)\) and \(O(t^6)\), respectively. For any remainder \(|r_n|\le Kt_n^j\) we have \(|r_{n+1}-r_n|\le2Kt_n^j\). Here \(j=5\) suffices for both terms. For the leading term alone, \(2Kt_n^4=o(t_n^3)\) would already suffice.
\end{proof}

\begin{thm}[Rise and fall of the rank-three proportion]\label{peak}
The sequence \(u_n\), \(n\ge2\), increases strictly from \(n=35\) to its unique global maximum at \(n=3815\) and decreases strictly thereafter. The least \(N\) for which \(u_{n+1}<u_n\) for all \(n\ge N\) is \(3815\).

On the initial interval we have \(u_2=u_3=0\). For \(3\le n<35\) the step from \(u_n\) to \(u_{n+1}\) is a strict decrease if \(n\in S\) and a strict increase otherwise, where
\[
 S=\{4,5,8,9\}\cup\{12,14,\ldots,34\}.
\]
\end{thm}
\begin{proof}
Write \(E_n=E(n)\), \(V_n=M_n-2L_n=2U_3(n)-E_n\). Since \(0\le L_n\le2nA_n\) by Lemma~\ref{coarse},
\[
\begin{aligned}
 \Delta_n&:=2E_nE_{n+1}(u_n-u_{n+1})=V_nE_{n+1}-V_{n+1}E_n\\
 &\ge b_n:=(M_n-4nA_n)E_{n+1}-M_{n+1}E_n .
\end{aligned}
\]
The exact difference is
\[
 \Delta_n-b_n=2(2nA_n-L_n)E_{n+1}+2L_{n+1}E_n\ge0 .
\]
Here \(E_n>0\) for \(n\ge2\), since \((n)\) and \((n-1,1)\) are adjacent. We use \(L_n\le2nA_n\) at the earlier index and only \(L_{n+1}\ge0\) at the later one.

The integer recurrences in Section~\ref{finite} give \(E_n,M_n,A_n\) through \(70000\) and \(L_n\) through \(17300\). We find \(U_3(2)=U_3(3)=0\). The first 33 comparisons give \(\Delta_2=0\) and, for \(3\le n<35\), \(\Delta_n>0\) on \(S\) and \(\Delta_n<0\) elsewhere. In particular \(u_{34}>u_{35}\). The remaining finite tests give
\[
\begin{array}{llr}
 \Delta_n<0 &35\le n<3815 &3780\text{ comparisons},\\
 \Delta_n>0 &3815\le n<17300 &13485\text{ comparisons},\\
 b_n>0 &17300\le n<70000 &52700\text{ comparisons}.
\end{array}
\]
The test at \(n=17299\) uses \(L_{17300}\). The third line requires no loss counts and ends with \(E_{70000},M_{70000}\). Among \(2\le n<70000\), the last \(b_n\le0\) occurs at \(17287\). To indicate the scale, the maximum rounded to 16 decimal places is \(0.5003477093610612\), and integer cross-multiplication gives
\[
 6.6102<10^{12}(u_{3815}-u_{3814})<6.6103,\qquad
 5.1586<10^{11}(u_{3815}-u_{3816})<5.1587 .
\]
Appendix~\ref{double} proves \(b_n>0\) for every \(n\ge70000\). Thus \(u_n\) decreases strictly from \(3815\), and \(u_{3814}<u_{3815}\) proves minimality. The initial values satisfy \(\max_{2\le k<35}u_k=u_4=2/5<1/2<u_{3815}\), by the same integer calculation. Together with the strict rise from \(35\), this proves uniqueness of the global maximum.
\end{proof}

\paragraph{Reproducing the finite tests.}
Run \mbox{\texttt{python3 anc/reproduce.py}} in the directory containing \texttt{main.tex}. The programs regenerate the integer arrays from scratch using the avoidance series and the deletion identity below. The program \texttt{finite.py} uses cross-products and also compares all \(3813\) earlier values directly with \(u_{3815}\).

For each array, list the values in order of increasing \(n\) as decimal integers separated by single line feeds, with no final line feed. For \(E_n,M_n,A_n\) from \(2\) to \(70000\) and \(L_n\) from \(2\) to \(17300\), the SHA-256 digests begin with \texttt{ca618dfb94b0ff21}, \texttt{399769fa2ad1de10}, \texttt{0c719033c0d4fbab} and \texttt{e32696bc90888d19}, respectively.

Independent checks include formal series division, the product of \(P\) with the avoidance series from \eqref{ratio} and a second enumeration of losses. For the latter, orient each loss with no staircase endpoint from its admissible endpoint. It has \(\Delta d=-1\) and creates a forbidden corner. Count only upwards moves and double by transposition. In increasing order of size the two non-zero flows across the cuts \(i\,|\,i+1\) are \(-1,+1\). For flows \(j_i\), the new multiplicity is \(m_i+j_{i-1}-j_i\), allowing the first cut at zero. The cuts locate the removed and inserted cells uniquely. If the cuts are consecutive, the common original size must occur at least twice. Every move away from a staircase of area \(T_s\) loses one or two sizes. In the first case the other endpoint has \(\eps=0\) by Proposition~\ref{signs}, and in the second it has \(\eps=1\) by the deletion rule. Both cases preserve dimension, so add \(s(s-1)\) once by \eqref{degree}. The first case creates no forbidden corner and the second loses two sizes, so neither passes the preceding joint test.

\paragraph{A deletion identity for losses.}
We can count losses without marking two sites during the scan. Call a repeated size immediately above a gap a \emph{defect}. For a diagram \(\xi\vdash n+1\), let \(r\) count its defects and \(Z\) its deletions of mark zero. Among these let \(Z_0\) count those leaving an admissible diagram. Let \(W_1\) count deletions of mark \(-1\) leaving an inadmissible diagram. Then
\[
 L_n=\sum_{\xi\vdash n+1}
 \left(\one_{r=0}Z_0 W_1+\one_{r=1}Z\right)
       +\sum_{s\, :\,T_s=n}s(s-1).
\]
To prove the identity, first set aside edges incident with a staircase. In every remaining loss the endpoint with more sizes is admissible and has exactly one more size than the inadmissible endpoint, by \eqref{epsilon}. If \(r=0\), no deletion can gain a size. The marks must therefore be \(0,-1\), in that order. The first deletion must preserve admissibility and the second must destroy it. This gives \(Z_0W_1\).

If \(r>0\), the only way to remove a defect at \(i\) is to shorten a part of size \(i\). This fills the gap at \(i-1\) with a singleton, leaves \(i\) occupied and creates no defect. Its mark is \(+1\). Hence \(r=1\) is necessary. For \(r=1\) this deletion is unique and every neutral deletion leaves the defect in place, giving \(Z\) choices for the other endpoint. There is no factor of two. The marks order the endpoints, and each edge determines its union. An edge losing one size from a staircase cannot end at an inadmissible partition by Proposition~\ref{signs}. Edges losing two sizes have a different mark difference. This proves that the staircase contribution above is disjoint.

For the local count in an admissible \(\xi\), call a singleton immediately above a gap a \emph{start}. A deletion is unsafe if it creates a defect. Neutral deletions occur at starts and repeats. Shortening a start opens a gap below the next size. Shortening a repeat increases the multiplicity just below it. Thus the unsafe neutral deletions are precisely the two sites of each adjacent start--repeat pair. A deletion of mark \(-1\) removes a singleton whose predecessor is occupied. It is unsafe precisely when that predecessor is a start or the next size is repeated. These are the only possibilities, and a deletion meeting both conditions counts once. The virtual zero is occupied and is never a start. These rules give the scan in \texttt{rebuild.py}.

For example, shortening the part of size \(3\) in \(\xi=(4,4,3,2)\) gives \((4,4,2,2)\), with defects at both \(2\) and \(4\). The two safe neutral deletions shorten parts of sizes \(2\) and \(4\). Thus \(Z_0=2\) and \(W_1=1\), giving two losses. This is the smallest such example, since a start \(a\ge2\), a singleton \(a+1\) and two parts of size \(a+2\) require area at least \(4a+5\ge13\).

\appendix
\section{Uniform estimates for the restricted series}\label{sector}
\begingroup
\setlength{\abovedisplayskip}{7.8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{7.8pt plus 2pt minus 3pt}
We prove Lemma~\ref{sectorlemma}. In this appendix \(s=u+\ii y\), where \(u>0\) is small and \(|y|\le\eta u\). We use \(k\) for a site index and \(\ii\) for the imaginary unit. The estimates are uniform from the first site to infinity.

\subsection{Ratios to second order}
Take \(\eta=1/16\). For \(v=\sigma+\ii\theta\), \(\sigma\ge0\), \(|\theta|\le\eta\sigma\), we have
\[
 |w(v)|\le w(\sigma)+|\theta|\e^{-3\sigma}
 \le 4/27+\eta/(3\e)<0.16 .
\]
Thus \(\Re(1-4\e^{-2s}w(v))\ge0.36\), since \(|\e^{-2s}|\le1\). Use the principal square root and logarithms continued from positive real arguments. In \eqref{ratio} take \(v_k=\e^{-2s}w(ks)\), where \(ks\) is the site index times \(s\). This bound holds simultaneously at every site. The finite avoidance recurrence is a polynomial identity. In fact the map \(r\mapsto1-v_k/r\) preserves the disc \(|r-1|\le1/4\), and \(|r_k-1|\le(4/3)|v_k|\). Induction gives non-zero finite ratios, and the sum of these deviations is locally uniformly finite for \(u>0\). The product therefore has a non-zero limit. Finite avoidance sums converge to the restricted series by absolute domination with the geometric product at \(\e^{-u}\), proving the complex version of \eqref{ratio}.

For a continuous spatial variable \(v\), write
\[
 V=\e^{-2s}w(v),\quad Z=\frac{1+\sqrt{1-4V}}2,\quad
 Y=\log Z,\quad a=\frac{V}{Z^2}=\frac1Z-1,\quad b=\frac{a}{1-a}.
\]
All spatial derivatives below keep \(s\) fixed. The fixed point \(Z\) lies strictly inside the same disc, uniformly, since \(\Re\sqrt{1-4V}\ge0.6\) and
\[
 |1-Z|=\left|\frac{2V}{1+\sqrt{1-4V}}\right|\le0.2.
\] The functions \(Y,a,b\) and their required derivatives are \(O(\e^{-2\Re v})\), since the discriminant has modulus at least \(0.36\). Put
\begin{equation}\label{gh}
 g=-bY',\qquad h=b(-g'+Y''/2)-\frac{a(1+a)}{2(1-a)^3}(Y')^2,
 \qquad T=Y+sg+s^2h .
\end{equation}

The logarithmic map \(\Phi_V(p)=\log(1-V\e^{-p})\) has at \(Y\) the derivatives \(a,-a(1+a)\) of orders one and two. Its previous approximate input is
\[
 T(v-s)-Y(v)
 =s(g-Y')+s^2(h-g'+Y''/2)+O(u^3\e^{-2\Re v})
\]
at \(v=ks,\ k\ge1\). Comparing powers gives
\(g=a(g-Y')\) and
\(h=a(h-g'+Y''/2)-a(1+a)(g-Y')^2/2\), exactly \eqref{gh}. Thus \(T(ks)-\Phi_{v_k}(T((k-1)s))=O(u^3\e^{-2ku})\). The derivatives have the stated exponential decay on each step. The argument of the logarithm stays uniformly away from zero, as the following bound shows.

For small \(u\), \(|\e^{T}|\ge0.75\) by the strict margin for \(Z\). In particular \(|V\e^{-p}|\le0.16/0.75<1\) for \(p=T\) or \(\log r_k\), so the logarithm in \(\Phi_V\) uses its branch at one. The same lower bound on \(|\e^p|\) holds along the segment from \(T((k-1)s)\) to \(\log r_{k-1}\), since \(\Re p\) varies linearly. It also holds on the segment from \(Y(ks)\) to the approximate input used in the Taylor expansion. On this segment
\[
              |\Phi_V'|\le\frac{0.16}{0.75-0.16}<0.28 .
\]
Thus \(e_k=|\log r_k-T(ks)|\) satisfies \(e_k\le0.28e_{k-1}+O(u^3\e^{-2ku})\). At zero \(Y=g=h=0\). Since \(\sum_{k\ge1}\e^{-2ku}=O(u^{-1})\), summing the inequality over any finite prefix and moving the contraction term to the left gives \(\sum e_k=O(u^2)\).

Euler--Maclaurin on the ray \(s[0,\infty)\), followed by contour rotation, gives
\begin{equation}\label{em}
 \sum_{k\ge1}\log r_k=
 \frac1s\int Y+\int g+s\int h-\frac{s}{12}Y'(0)+O(u^2).
\end{equation}
In \eqref{em} and below, integrals without limits run from \(0\) to \(\infty\) in \(v\) along the positive real axis, with \(s\) fixed. For \(Y\) retain the first derivative term, with the next term and the remainder bounded by \(O(u^3)\) using the integrable fourth derivative. For \(g\) use the trapezoidal rule with error \(O(u)\) in the sum, and for \(h\) an \(O(1)\) error. Both missing half-endpoint terms for \(Y,g\) vanish. More explicitly, on the variable \(\xi\ge0\), the \(j\)th derivative of \(Y(s\xi)\) has integral of its modulus \(O(|s|^j/u)\). Use \(j=4\) for the Euler--Maclaurin remainder, and the same bounds with \(j=2,1\) for \(g,h\), respectively. After multiplication by \(s,s^2\) the latter errors are \(O(u^2)\). For fixed \(s\) the functions are analytic in the sector, including at the origin. With \(\phi=\arctan(1/16)\), the connecting arcs of radii \(r,R\) contribute \(O(r)\) and \(O(R\e^{-2R\cos\phi})\), uniformly in \(s\). Hence rotation is legitimate.

Since \(b=(1-Z)/(2Z-1)\) and \(Y'=Z'/Z\), the integrand \(g\) is a total derivative. Indeed \(-(1-Z)/(Z(2Z-1))\) has a primitive on \(|Z-1|<1/4\), and \(Z\) starts and ends at one. Thus \(\int g=0\). In \(\int h\) integrate the terms with \(g',Y''\) by parts. The boundary terms vanish because \(b(0)=b(\infty)=0\). As \(b'=-(1+a)Y'/(1-a)^2\), the integrated part is
\[
 \int b'(g-Y'/2)=\int\frac{(1+a)^2}{2(1-a)^3}(Y')^2 .
\]
Subtracting the last term of \eqref{gh} leaves
\begin{equation}\label{hsquare}
 \int h=\int\frac{1+a}{2(1-a)^3}(Y')^2
       =\int\frac{(w')^2}{2D_*^5}+O(u).
\end{equation}
For the last equality set \(s=0\), so that \(1+a=1/z,\ 1-a=D_*/z\) and \(Y'=-w'/(zD_*)\). The error follows by the same uniform derivative bounds.

Finally \(Y'(0)=-\e^{-2s}\). At a fixed \(v\), differentiation of the shift \(\e^{-2s}\) gives
\[
 \left.\partial_sY\right|_{s=0}=D_*^{-1}-1,\qquad
 \left.\partial_s^2Y\right|_{s=0}=-4w/D_*^3 .
\]
The third derivative has an integrable majorant. Inserting the resulting Taylor expansion of \(\int Y\) into \eqref{em} gives the constant \(\log A\) and the integral terms of \eqref{constants}. The endpoint contributes \(s/12\) and \eqref{eta} contributes \(-s/24\), leaving \(s/24\). Together with \eqref{Cint} this proves \eqref{sectorF}.

\subsection{Forward and backward normalisation}
Write \(x_k=\e^{-ks}\), \(W_k=W(x_k)\), \(B_k=W_k/r_{k-1}\), using the ratios in \eqref{ratio}. The row and column of \(W_k\) record occupation just before and just after reading site \(k\). Start at the occupied virtual zero, \(\ell_0=(0,1)\), and let \(\ell_k=\ell_{k-1}B_k\). Then
\begin{equation}\label{messages}
 \ell_k=\left(\frac{1-x_k}{r_{k-1}},1-\frac{1-x_k}{r_{k-1}}\right).
\end{equation}
Indeed the row sums of \(W_k\) are \(1-x_k^2,1\), so the total before dividing is \(1-(1-x_{k-1})x_k^2/r_{k-2}=r_{k-1}\) for \(k\ge2\), and one at \(k=1\). The first column proves the formula.

Let \(b_k=1-v_k/b_{k+1}\) be the backward limit obtained by starting with a terminal value one and sending its index to infinity. The same invariant disc and the contraction bound \(\rho=0.16/0.75^2<1\) prove existence and independence of the terminal value in the disc. Define
\[
 f_k=(1-x_{k+1}^2/b_{k+1},1)^{\mathsf T},\qquad
 R_k=\frac{f_k}{\ell_k f_k}\quad(k\ge0).
\]
Direct multiplication gives \(W_k f_k=(b_k-x_k^2,b_k)^{\mathsf T}=b_k f_{k-1}\).
Also \(\ell_k f_k=1-v_k/(r_{k-1}b_{k+1})\) for \(k\ge1\), of modulus at least \(1-\rho\), and \(\ell_0 f_0=1\). Hence \(B_kR_k=R_{k-1}\), with uniformly bounded vectors.

Let \(P_k\) have columns \(R_k\) and \((-\ell_{k,2},\ell_{k,1})^{\mathsf T}\), numbering components from one. Its determinant is one because \(\ell_kR_k=1\). The entries of \(\ell_k\) have moduli at most \(8/3,11/3\), respectively, and those of \(f_k\) at most \(7/3\). Since \(|\ell_k f_k|\ge1-\rho\), every entry of \(P_k\) and \(P_k^{-1}\) has modulus less than four. The second column spans the kernel of \(\ell_k\), which \(B_k\) maps into the kernel of \(\ell_{k-1}\). Thus \(P_{k-1}^{-1}B_kP_k\) is diagonal with entries \(1,\det B_k\). Multiplying these identities gives the exact factorisation
\begin{equation}\label{product}
 B_{a+1}\cdots B_b
 =P_a\begin{pmatrix}1&0\\0&\prod_{k=a+1}^b\det B_k\end{pmatrix}P_b^{-1}
 =R_a\ell_b+O(\rho^{b-a}).
\end{equation}
Indeed \(\det B_k=w(ks)/r_{k-1}^2\), so its modulus is at most \(\rho\). The first row of \(P_b^{-1}\) is \(\ell_b\). The error bound holds entrywise, with constant \(16\), even for \(a=b\) when the left side is the identity. To identify the boundary vectors with the finite sums, use the terminal column \(\mathbf 1=(1,1)^{\mathsf T}\). Since \(\ell_b\mathbf 1=1\), we have \(B_{a+1}\cdots B_b\mathbf 1=R_a+O(\rho^{b-a})\) as \(b\to\infty\). The scalar factor \(\prod_{k=1}^b r_{k-1}\) tends to \(F(s)/P(\e^{-s})\).

\subsection{Two insertions}
For a specified word \(m\) starting at \(k\ge1\), replace \(B_j\), \(k\le j<k+4\), by \(\widehat W_{m_{j-k+1}}(x_j)/r_{j-1}\). Denote the resulting four-factor product by \(V_k(m)\). Every test requires a positive donor, so \(\|V_k(m)\|=O(\e^{-ku})\). The quotient of the single-word series by \(F(s)\) is
\(\ell_{k-1}V_k(m)R_{k+3}\)
by \eqref{product}. For two words \(m,m'\) with starts \(k<j,\ j-k\ge4\), the joint quotient is exactly
\[
 \ell_{k-1}V_k(m)\bigl(B_{k+4}\cdots B_{j-1}\bigr)V_j(m')R_{j+3}.
\]
When \(j=k+4\) the middle product is the identity. In all cases its first term in \eqref{product} is \(R_{k+3}\ell_{j-1}\), which separates the two single-word quotients. The error in their product approximation is
\[
                 O\bigl(\e^{-(k+j)u}\rho^{j-k-4}\bigr).
\]

We give details of the uniform replacement by a single argument. The map with \(v_k\) sends \(z(ks)\) to within \(O(u)\) of itself because \(v_k-w(ks)=O(u)\), and \(z((k+1)s)-z(ks)=O(u)\). For \(d_k^+=|r_k-z(ks)|\) and \(d_k^-=|b_k-z(ks)|\) in the finite backward iteration this gives
\[
 d_k^+\le\rho d_{k-1}^++C_0u,\qquad d_k^-\le\rho d_{k+1}^-+C_0u.
\]
Here \(d_0^+=0\) and the bounded terminal error at \(l\) contributes \(O(\rho^{l-k})\). Summing the two geometric bounds and letting \(l\to\infty\) gives \(r_k,b_k=z(ks)+O(u)\). The same estimates hold after any bounded shift of index within the domain of the sequence. At the first window the incoming row \((0,1)\) is the frozen row at \(x=1\), within \(O(u)\) of the row at \(x_1\). At \(x=x_k\) the frozen row and unnormalised column are
\[
            \ell=((1-x)/z,1-(1-x)/z),\qquad f=(1-x^2/z,1)^{\mathsf T}.
\]
They are eigenvectors at \(z\), with \(f\ell/(\ell f)=\Pi(x)\) and \(\ell f=1-w/z^2\). All denominators are bounded away from zero. Moreover \(x_{k+d}-x_k=O(u\e^{-ku})\) for bounded \(d\). In replacing a product one factor at a time the donor retains a factor \(O(\e^{-ku})\), and its own replacement costs \(O(u\e^{-ku})\) since the relevant polynomial has zero constant term. We obtain
\[
          \ell_{k-1}V_k(m)R_{k+3}=p_{x_k}(m)+O(u\e^{-ku})
\]
uniformly, including \(k=1\) and the far tail.

To see the size of the summation error explicitly, let \(p(v)\) sum \(p_{\e^{-v}}(m)\) over the words for one sign and record. Along the ray,
\[
 \left|s\sum_{k\ge1}p(ks)-\int_{s[0,\infty)}p(v)\dd v\right|
 \le |s|\int_{s[0,\infty)}|p'(v)|\,|\mathrm{d}v|=O(u).
\]
Both \(p\) and \(p'\) decay exponentially, by the donor factor and the bounded denominators. Rotate the integral as in \eqref{em}, now with outer arc \(O(R\e^{-R\cos\phi})\). Since the local errors also sum to \(O(1)\), the sum of the actual single-word quotients for that record is \(I^\pm_\alpha/s+O(1)\).

The product of two such sums has error \(O(u^{-1})\), since each leading term is \(O(u^{-1})\). For each plus start at most seven minus starts intersect it, at offsets \(-3,\ldots,3\). Removing these pairs costs \(O(\sum_k\e^{-2ku})=O(u^{-1})\). The errors for disjoint starts sum to at most a constant times
\(\sum_k\e^{-2ku}\sum_{l\ge0}\rho^l=O(u^{-1})\)
in either spatial order. Here the term with \(l=0\) covers abutting windows and already costs \(O(u^{-1})\). The plus and minus starts are distinguished. The product already includes both orders, and the forced orientation in Lemma~\ref{aux} leaves no multiplicity factor. Absolute convergence permits all these sums. Applying the tests in \eqref{Jdef} proves \eqref{sectorY} and completes Lemma~\ref{sectorlemma}.

\subsection{Evaluation of the constants}\label{numerical}
\begingroup
\setlength{\abovedisplayskip}{7pt}\setlength{\belowdisplayskip}{7pt}
\setlength{\intextsep}{10pt}
\renewcommand{\arraystretch}{1.04}
For \(m\in\{0,1,2,3\}^4\) with no internal violation and with a donor, write \(k=\sum m_j\) and \(l=\#\{j:m_j<3\}\). In \eqref{trace} the first letter may require the preceding size to be occupied and the last may leave an empty site. Multiplying the row and column just derived gives the following density with respect to \(\dd x\) on \([0,1]\), including the Jacobian \(1/x\):
\begin{equation}\label{density}
 \frac{x^{k-1}(1-x)^l}{z^3 D_*}
 \left(1-\one_{m_1\ge2}\frac{1-x}{z}\right)
 \left(1-\one_{m_4=0}\frac{x^2}{z}\right).
\end{equation}
Here \(1-w/z^2=D_*/z\). Of the \(4^4\) words, \(140\) pass the initial restrictions and the plus donor test, and \(136\) pass the corresponding minus tests. Grouping by \eqref{flags} and the two changes gives the nine plus records and ten minus records in Table~\ref{each}.

Expanding both parentheses gives, for non-negative integers \(a,b,r\), integrals of the form
\begin{equation}\label{betasum}
 \int_0^1\frac{x^a(1-x)^b}{z^rD_*}\dd x
 =\sum_{j\ge0}\binom{2j+r}{j}\mathrm B(2j+a+1,j+b+1).
\end{equation}
In the coefficient integral for \(z^{-r}/D_*\), put \(w=y/(1+y)^2\). Thus \(z=1/(1+y)\), and the Jacobian leaves the coefficient of \(y^j\) in \((1+y)^{2j+r}\). For \(\log A\) use the density \(2x(1-x)/(zD_*)\). For \(b_*-1/24\) use
\[
 \frac{x^3(2-3x)^2}{2D_*^5}-\frac{2x(1-x)}{D_*^3}.
\]
The coefficients of \(w^j\) in \(D_*^{-3},D_*^{-5}\) are \(\binom{2j}{j}\) times \(2j+1,(2j+1)(2j+3)/3\), respectively. With \(a,b\) non-negative the absolute contribution of each basic term before its scalar multiplier is bounded by \(2^r(2j+3)^2(16/27)^j\), taking \(r=0\) for the last two expansions. From \(j=330\) use a geometric tail with ratio \((16/27)(665/663)^2\). In \eqref{Cseries} the tail after \(330\) terms is bounded by \((16/27)^{330}/(1-16/27)\) by retaining one factor of \(w\) in the integral. These bounds suffice for the displayed digits. Direct complex ball quadrature at 220 bits with the analytic square-root branch \cite{arb} gives overlapping enclosures for each of the 19 integrals and all three sums in \eqref{Jdef}.

\begin{table}[htbp]\centering
\caption{Integrated weights for the two tests. The records give the changes of \(d,K_2\) and the new flag, in that order. Values are rounded to 12 decimals.}\label{each}
\smallskip\small
\begin{tabular}{@{}rr@{\qquad\qquad}rr@{}}\toprule
 \multicolumn{2}{c}{\textbf{Plus test}}&\multicolumn{2}{c}{\textbf{Minus test}}\\
 \cmidrule(r){1-2}\cmidrule(l){3-4}
 \(\alpha\)&\(I^+_\alpha\)&\(\beta\)&\(I^-_\beta\)\\\midrule
\((-1,-1,1)\)&0.060424675321&\((-1,-1,0)\)&0.015367443424\\
\((-1,0,1)\)&0.148359953638&\((-1,0,0)\)&0.033737508331\\
\((-1,1,1)\)&0.045057231897&\((-1,0,1)\)&0.083887558460\\
\((0,-1,0)\)&0.100344594622&\((-1,1,0)\)&0.011319723566\\
\((0,0,0)\)&0.500411718004&\((-1,1,1)\)&0.049104951755\\
\((0,1,0)\)&0.100344594622&\((0,-1,0)\)&0.100344594622\\
\((1,-1,0)\)&0.011319723566&\((0,0,0)\)&0.500411718004\\
\((1,0,0)\)&0.033737508331&\((0,0,1)\)&0.056376955463\\
\((1,1,0)\)&0.015367443424&\((0,1,0)\)&0.100344594622\\
&&\((0,1,1)\)&0.064472395178\\
\bottomrule\end{tabular}
\end{table}

For the six pairs with flag zero, \(I^+_{(a,b,0)}=I^-_{(-a,-b,0)}\). Reverse the move \emph{before} capping. This is a bijection on the corresponding sets of allowed words with actual multiplicities. It preserves the sum of the four multiplicities and both boundary letters, hence the geometric weight and the two boundary factors. Summing and integrating gives the identity.
\endgroup

\clearpage
\endgroup
\section{The majority beyond the finite range}\label{explicit}
We prove Lemma~\ref{tail}. Since \(27799<130^2 C+1/24<27800\), suppose throughout that \(0<\tau\le1/130\) and \(n=C/\tau^2+1/24\).

\paragraph{The admissible count.}
By \eqref{boundA} and \(1-\e^{-\tau}\le\tau\),
\[
 \frac{4nA_n}{\tau\e^{2C/\tau}}\le
   4(C/\tau^2+1/24)\exp\{1+\tau/24-1/(6\tau)\}<0.000118 .
\]
The logarithmic derivative of the middle expression is greater than
\(-2/\tau+1/24+1/(6\tau^2)>0\), so its endpoint value suffices.

\paragraph{The central arc.}
Put \(s=\tau+\ii y,\ |y|\le\tau,\ q=\e^{-s},\ X=1-q\). Then
\(|X|\le|s|\e^{|s|}<0.0111\). For a polynomial \(B\) use the norm
\(\|B\|=\sum_j |[X^j]B(1-X)| (111/10000)^j\).
Direct expansion of \eqref{Rat} gives
\[
 \|60N_0-D_0\|<23.154<24,\qquad \|D_0-360\|<29.083<30 .
\]
For these rational checks replace each \(q^k\) by \(\sum_j(-1)^j\binom{k}{j}X^j\) before taking absolute values. The coefficient lists are generated in \texttt{weights.py}. Consequently \(|60XR(q)-1|\le24/330\). With \(a=(\sqrt2/130)\exp(\sqrt2/130)/2\), we have \(|X/s-1|\le a\) and
\[
                   |60sR(q)-1|\le (24/330+a)/(1-a)<0.081.
\]
In \eqref{eta}, \(\Re(1/s)\ge1/(2\tau)\). For \(\widehat q=\e^{-2\pi^2/\tau}\) the logarithm of the last product has modulus at most \(\widehat q/(1-\widehat q)^2\), so the product differs from one by less than \(10^{-20}\).

Set \(h=\sqrt{\tau/C}<0.069,\ y=\tau hv\). Since the exponent after extracting the linear eta term is \((n-1/24)s+C/s\), the central contribution to \(M_n\) divided by \(\tau\e^{2C/\tau}/(120\pi\sqrt{2\pi C})\) is
\begin{equation}\label{mainarc}
 \int_{-1/h}^{1/h}(1+\xi(v))\,
          \frac{\exp(-v^2/(1+\ii hv))}{\sqrt{1+\ii hv}}\dd v ,
 \qquad |\xi(v)|<0.082.
\end{equation}
The real part of this integral exceeds \(1.2\). Indeed the integrand without \(1+\xi\) is bounded in modulus by \(\e^{-v^2/2}\). The inverse square root differs from one by at most \(h|v|/2\), and the exponential differs from \(\e^{-v^2}\) by at most \(h|v|^3\e^{-v^2/2}\), integrating its derivative along \(0\le h'\le h\). The two error integrals are at most \(h\) and \(4h\), respectively. The omitted Gaussian tails are at most \(h\e^{-1/h^2}<10^{-20}\). The lower bound is therefore
\[
             \sqrt\pi-0.082\sqrt{2\pi}-5h-10^{-20}>1.2 .
\]

\paragraph{The rest of the circle.}
On \(\tau\le |y|\le\pi\) use \eqref{ordinaryarc} and Proposition~\ref{rational}. After division by \(\tau\e^{2C/\tau}\) the contribution in modulus is at most
\[
          42\tau^{-3}\e^{-0.49/\tau+\tau/24}<3\cdot10^{-20}.
\]
Its logarithmic derivative is \(0.49/\tau^2-3/\tau+1/24>0\), so the endpoint suffices. Hence
\[
 \frac{M_n}{\tau\e^{2C/\tau}}>
 \frac{1.2}{120\pi\sqrt{2\pi C}}-3\cdot10^{-20}>\frac1{2000}.
\]
Together with the admissible count this proves \eqref{both}. For the numerical bounds take \(3.14159<\pi<3.14160\). For \(0\le x\le64\) use the degree \(200\) Taylor sum for \(\e^x\) with tail at most \(x^{201}/(201!(1-64/202))\). For \(x>64\) use \(\e^{-x}<\e^{-64}\).

\clearpage
\section{An explicit sign for the difference of two ratios}\label{double}
We complete Theorem~\ref{peak} by proving \(b_n>0\) for \(n\ge70000\). Separate approximations for the four coefficients in a determinant would have to survive cancellation. On one circle the cancellation can be performed inside the integral, giving a positive quadratic factor.

\subsection{Two coefficients on one circle}
Fix \(n\ge70000\). For both \(n\) and \(n+1\) we use the radius \(\e^{-\tau}\), where
\[
 \tau=\sqrt{\frac C{n-1/24}}\le\frac1{205},\qquad
 h=\sqrt{\frac{\tau}{C}}<0.055,\qquad
 K=\frac1{4\pi\sqrt{2\pi C}}>0.024.
\]
For \(j=0,1\) set
\begin{equation}\label{scale}
 \widehat E_j=\frac{E_{n+j}}{K\e^{2C/\tau+j\tau}},\qquad
 \widehat M_j=\frac{M_{n+j}}{K\e^{2C/\tau+j\tau}},\qquad
 \mathcal D=\widehat M_0\widehat E_1-\widehat M_1\widehat E_0 .
\end{equation}
Write \(q=\e^{-s}\) with \(s=\tau+\ii y\), \(-\pi\le y\le\pi\). Since \(y\) increases clockwise, the reversal of the integration limits cancels the minus sign in \(\dd q/q=-\ii\dd y\). By \eqref{Rat} and \eqref{edges},
\[
 \Lambda(s)=\frac{R(\e^{-s})}{R_E(\e^{-s})}=\frac{F_0(q)}{D_0(q)},
 \qquad F_0(q)=(1-q^2)N_0(q)/q^2 .
\]
On the central arc \(|y|\le\tau\), set \(y_v=\tau hv,\ z_v=1+\ii hv,\ s_v=\tau z_v\). Then
\[
 (n-1/24)s_v+C/s_v-2C/\tau=-v^2/z_v.
\]
Define
\begin{equation}\label{common}
 H_0(s)=2s^2 R_E(\e^{-s})P(\e^{-4\pi^2/s}),\qquad
 H(v)=z_v^{-3/2}\e^{-v^2/z_v}H_0(s_v)
\end{equation}
on \([-1/h,1/h]\), and set \(H(v)=0\) elsewhere. The powers of \(s\) and \(z_v\) use the branches positive on the positive real axis. Denoting central parts by a superscript \({\rm c}\), we have
\[
 \widehat E_j^{\rm c}=\int H(v)\e^{\ii j y_v}\dd v,\qquad
 \widehat M_j^{\rm c}=\int H(v)\Lambda(s_v)\e^{\ii j y_v}\dd v .
\]
Indeed \eqref{eta} supplies \(\sqrt{s/(2\pi)}\). Multiplying by \(\dd y/(2\pi)=\tau h\dd v/(2\pi)\) and dividing by \(2s^2\) gives \(Kz_v^{-3/2}\dd v\). The extra factor \(\e^{j s_v}\) leaves only the phase \(\e^{\ii j y_v}\) after the division in \eqref{scale}.

In the determinant \(\mathcal D^{\rm c}\) formed from these central parts, integrate over \([-1/h,1/h]^2\). The multiplier before symmetrisation is \(\Lambda(s_v)(\e^{\ii y_w}-\e^{\ii y_v})\). Interchange \(v,w\) in half of the double integral. The multiplier of \(H(v)H(w)\) becomes
\[
 \tfrac12\big(\Lambda(s_v)-\Lambda(s_w)\big)\big(\e^{\ii y_w}-\e^{\ii y_v}\big).
\]
Writing \(d_y=y_v-y_w\), we have \((s_v-s_w)(-\ii d_y)=d_y^2=(\tau h)^2(v-w)^2\). This accounts for the positive sign. Thus, with continuous values on the diagonal,
\begin{equation}\label{symmetry}
\begin{aligned}
 \mathcal D^{\rm c}
   &=\frac{(\tau h)^2}{60}
       \iint (v-w)^2 H(v)H(w)B(v,w)\dd v\dd w,\\
 B(v,w)&=30\,\frac{\Lambda(s_v)-\Lambda(s_w)}{s_v-s_w}\,
            \frac{\e^{\ii y_v}-\e^{\ii y_w}}{\ii(y_v-y_w)} .
\end{aligned}
\end{equation}

\subsection{Uniform bounds on the central arc}
Put \(\chi=7/1000\). On both segments \([s_v,s_w]\) and \([0,s_v]\) we have \(\Re s\ge0\), hence
\[
 |1-\e^{-s}|\le |s|\int_0^1|\e^{-as}|\dd a\le |s|\le \sqrt2/205<\chi .
\]
Use \(\|P_0\|_\chi=\sum_l |[X^l]P_0(1-X)|\chi^l\) for polynomials. With primes on polynomials denoting \(q\)-derivatives, expansion as in Appendix~\ref{explicit} gives
\[
 \|D_0-360\|_\chi<19,\qquad
 \|-30q(F_0'D_0-F_0D_0')-D_0^2\|_\chi<12614 .
\]
Here \(F_0\) is a polynomial because \(q^2\) divides \(N_0\). The two finite rational sums are reproduced in \texttt{determinant.py}. Differentiating with respect to \(s\) introduces \(-q\), so
\[
 |30\Lambda'(s)-1|<12614/341^2<0.14,\qquad |\Lambda(s)|\le 1.14\chi/30
\]
by integration from \(\Lambda(0)=0\). There is no pole on either segment, since \(|D_0|>341\). The first divided difference in \eqref{symmetry} averages \(\Lambda'\) along a segment. The second averages \(\e^{\ii y}\) between \(y_v\) and \(y_w\) and differs from one by at most \(\tau\). On the diagonal these averages are \(\Lambda'(s_v)\) and \(\e^{\ii y_v}\), respectively. It follows that
\begin{equation}\label{Bbound}
                   |B(v,w)-1|\le0.14+1.14\tau<0.15 .
\end{equation}

On the central arc \(\Re(1/s)\ge1/(2\tau)\), so the transformed product in \eqref{common} differs from one by less than \(10^{-20}\), as in Appendix~\ref{explicit}. Also
\[
 2s^2R_E(\e^{-s})=\left(\frac{\sinh s}{s}\,\frac{\e^s-1}{s}\right)^{-1}.
\]
The two factors inside the parentheses differ from one by at most \(\chi^2\e^\chi/6\) and \(\chi\e^\chi/2\), respectively, by their power series. Geometric expansion of the reciprocals gives
\[
 |H_0(s)-1|\le
 \frac{1+10^{-20}}{(1-\chi^2\e^\chi/6)(1-\chi\e^\chi/2)}-1<0.005 .
\]

\subsection{Moments and the sign}
For \(|v|\le6\), \(1/(1+36h^2)>0.9\). Differentiate \(z_v^{-3/2}\e^{-v^2/z_v}\) in the real parameter \(h\) and integrate from zero to \(h\). The derivative has modulus at most \((3|v|/2+|v|^3)\e^{-0.9v^2}\) throughout. Separating the error in \(H_0\) first gives
\[
 |H(v)|\le1.005\e^{-0.9v^2},\qquad
 |H(v)-\e^{-v^2}|\le(0.005+1.5h|v|+h|v|^3)\e^{-0.9v^2}.
\]
On the remaining support of \(H\), \(h|v|\le1\), so \(|H(v)|\le1.005\e^{-v^2/2}\). For each of the moments of orders zero and two the combined contribution of \(|H|+\e^{-v^2}\) on both tails \(|v|>6\) is less than
\[
        2\cdot2.005(6+1/6)\e^{-18}<10^{-6},
\]
by integration by parts with weight \(v^2\).

In this subsection write \(m_j=\int v^j H(v)\dd v\), \(a_j=\int |v|^j|H(v)|\dd v\), all integrals over the real line. Write \(\mathcal G_j(c)=c^{-(j+1)/2}\Gamma((j+1)/2)\) for the corresponding absolute Gaussian moment with exponent \(-cv^2\), and \(\mathcal G_j=\mathcal G_j(0.9)\) locally. For \(j=0,2\),
\[
 \begin{aligned}
 a_j&\le1.005\mathcal G_j+10^{-6},\\
 |m_j-\mathcal G_j(1)|&\le0.005\mathcal G_j+0.0825\mathcal G_{j+1}+0.055\mathcal G_{j+3}+10^{-6}.
 \end{aligned}
\]
As \(H(-v)=\overline{H(v)}\), the even moments are real and \(m_1\) is purely imaginary. Substituting \(\mathcal G_0(c)=\sqrt{\pi/c},\ \mathcal G_1(c)=1/c\) and \(\mathcal G_{j+2}(c)=(j+1)\mathcal G_j(c)/(2c)\) gives
\[
             a_0<1.89,\quad a_2<1.05,\quad m_0>1.59,\quad m_2>0.61 .
\]
With \(B=1\) the double integral in \eqref{symmetry} is \(2(m_0m_2-m_1^2)\ge2m_0m_2\). For the error the integral with \(|H(v)H(w)|\) in place of \(H(v)H(w)\) and \(B=1\) is \(2a_0a_2\), since \(|H|\) is even. The real coefficients of \(P,R,R_E\) give \(\Lambda(s_{-v})=\overline{\Lambda(s_v)}\) and \(B(-v,-w)=\overline{B(v,w)}\). Pairing \((v,w)\) with \((-v,-w)\) therefore shows that \(\mathcal D^{\rm c}\) is real. Using \eqref{Bbound} we obtain
\begin{equation}\label{centbound}
 \mathcal D^{\rm c}>
 \frac{\tau^3}{60C}\big(2\cdot1.59\cdot0.61-0.15\cdot2\cdot1.89\cdot1.05\big)
 >\frac{1.2\tau^3}{60C}.
\end{equation}

\subsection{The rest of the circle and the loss}
On \(\tau\le |y|\le\pi\) use \eqref{ordinaryarc}, Proposition~\ref{rational} and
\(|R_E(q)|\le R_E(\e^{-\tau})\le1/(2\tau^2)\). The last inequality follows from the hyperbolic identity above on the positive axis. As \(n\tau=C/\tau+\tau/24\), each of the four normalised outer parts has modulus at most
\[
 \omega=\frac{42}{K\tau^2}\exp(-0.49/\tau+\tau/24)<10^{-18}\tau^3.
\]
Indeed the logarithmic derivative of \(\omega/\tau^3\) is \(0.49/\tau^2-5/\tau+1/24>0\), and the bound holds at \(1/205\). Each central part has modulus less than \(1.89\) by the bounds on \(a_0,\Lambda\). Expanding the two products in \eqref{scale} gives four terms linear in an outer part and two quadratic terms. Hence
\[
 |\mathcal D-\mathcal D^{\rm c}|\le4\cdot1.89\omega+2\omega^2
       <\frac{0.1\tau^3}{60C}.
\]
Together with \eqref{centbound} this yields
\[
        \mathcal D>\frac{1.1\tau^3}{60C}>0.011\tau^3,\qquad
        0<\widehat E_1<2.
\]
It remains to subtract the allowance for losses. Equations \eqref{scale} and \eqref{boundA} give
\begin{equation}\label{lossbound}
\begin{aligned}
 \frac{b_n}{K^2\e^{4C/\tau+\tau}}
 &=\mathcal D-\frac{4nA_n\widehat E_1}{K\e^{2C/\tau}},\\
 \frac{4nA_n\widehat E_1}{K\e^{2C/\tau}\tau^3}
 &\le\frac8K\left(\frac C{\tau^2}+\frac1{24}\right)
   \tau^{-2}\exp\left(1+\frac{\tau}{24}-\frac1{6\tau}\right)<0.004 .
\end{aligned}
\end{equation}
Here \(1-\e^{-\tau}\le\tau\), and \eqref{boundA} gives \(A_n\le\tau\exp(2C/\tau+1+\tau/24-1/(6\tau))\). The logarithmic derivative of the last majorant exceeds \(1/(6\tau^2)-4/\tau+1/24>0\). At \(1/205\) the bound \(K>0.024\) already puts the majorant below \(0.00382\). All endpoint comparisons can be made with \(3.14159<\pi<3.14160\), \(\e^\chi\le1/(1-\chi)\) and \(\e^{-x}\le1/\sum_{j=0}^{240}x^j/j!\) for \(x>0\). Combining the two bounds gives
\[
 \frac{b_n}{K^2\e^{4C/\tau+\tau}\tau^3}>0.011-0.004=0.007
 \qquad(n\ge70000).
 \qquad\square
\]

\clearpage
\section*{Reproducibility and use of AI}
\addcontentsline{toc}{section}{Reproducibility and use of AI}
\paragraph{Running the programs.}
Extract the source archive, keeping \texttt{main.tex} and the \texttt{anc/} directory together. The command in Section~\ref{monotone} requires Python with \texttt{python-flint}, \texttt{gmpy2}, \texttt{sympy} and \texttt{mpmath}. Run \mbox{\texttt{python3 anc/reproduce.py -h}} for the tested versions and installation command. Keep Python assertions enabled. Each run creates a fresh directory containing the integer arrays and a log for each test. No input arrays or network access are required.

\paragraph{Integer calculations.}
The avoidance product in \eqref{ratio} gives \(Q_0=Q_{-1}=1\) and
\[
 Q_i=Q_{i-1}-q^{2i+2}(1-q^i)Q_{i-2}\qquad(i\ge1).
\]
For \(i\ge1\), \(Q_i\) denotes the product of the first \(i\) ratios. Through degree \(70000\), the coefficients of \(P Q_{34999}\) are the required \(A_n\). For \(L_n\) the program scans the union in increasing order of size. On prefixes free of defects it sums \(1,Z_0,W_1,Z_0W_1,Z\), retaining separate totals for the last sites needed to detect a start or a pending unsafe deletion. On prefixes with one defect it sums \(1,Z\). In an upper diagram of area at most \(N\), a part larger than \(\lfloor N/2\rfloor+1\), where \(N=17301\), must be a singleton separated by a gap. Shortening it is neutral and leaves the set of defects unchanged. Prefix summation accounts for all these parts.

The program stores polynomial coefficients in blocks of \(576\) bits. For each area up to \(N\) there are at most \(p(N)\) prefixes, each with at most \(N\) deletions. The updates add or remove subclasses and sum a geometric series over distinct final multiplicities. Even the intermediate sums are bounded by \(64(N+1)^3p(N)<2^{576}\). Subtractions leave non-negative coefficients. Thus the blocks neither carry nor borrow from one another. Separate computations using individual arbitrary-precision integers in C++ gave identical arrays.

\paragraph{What the checks establish.}
The sign tests use exact integers. Rational arithmetic verifies the scalar bounds in Appendices~\ref{explicit} and~\ref{double}. The enclosures for the weights use ball arithmetic and a separate calculation with rational tail bounds. Agreement of intervals is a check on the calculations. The six exact equalities follow from reversal in Appendix~\ref{numerical}. The proofs on the infinite ranges use analytic estimates.

\paragraph{Contributions and AI use.}
Fedor B. Lyudogovskiy set the scope of the study and arranged for mathematical feedback on successive drafts. ChatGPT (OpenAI) developed and checked the results and proofs, searched the literature, wrote and ran the programs, and prepared the tables and the English text.

Claude (Anthropic) identified an error concerning staircases in an earlier proof, clarified the question about mixed edges and noted the symmetry of six pairs of weights. Claude observed the peak at \(3815\) and the subsequent decrease through \(10000\). ChatGPT derived the lower bound \(b_n\) and proved the decrease on the entire remaining range. In a later review Claude identified the start of the final rise at \(35\), the earlier exceptions and the example \((4,4,3,2)\) of possible double counting. Claude also checked the supplied integer arrays. Gemini (Google) reviewed an earlier draft and later examined Corollary~\ref{decrease}. ChatGPT derived the deletion identity, checked the observations and incorporated the complete sign pattern into Theorem~\ref{peak}. These AI reviews do not constitute human peer review. The author takes responsibility for the submitted version.


\clearpage
\begin{thebibliography}{99}
\addcontentsline{toc}{section}{References}
\small\raggedright
\setlength{\itemsep}{3.4pt plus 1pt}\setlength{\parsep}{0pt}
\bibitem{ak} E.~E. Anible and W.~J. Keith,
\emph{Colored partitions and the hooklength formula: partition statistic identities},
\href{https://math.colgate.edu/~integers/uproc2/uproc2.pdf}{Integers \textbf{20A} (2020), A2}.
\bibitem{bb} D. Betea and J. Bouttier,
\emph{The periodic Schur process and free fermions at finite temperature},
\arx{1807.09022v2} (2019). \doi{10.1007/s11040-018-9299-8}.
\bibitem{corners} A. Blecher, C. Brennan, A. Knopfmacher and T. Mansour,
\emph{Counting corners in partitions},
Ramanujan J. \textbf{39} (2016), 201--224. \doi{10.1007/s11139-014-9666-4}.
Numbering follows the \href{https://www.researchgate.net/publication/273286302_Counting_corners_in_partitions}{authors' text}.
\bibitem{bkpr} K. Bringmann, B. Kane, D. Parry and R. Rhoades,
\emph{On the Andrews--Zagier asymptotics for partitions without sequences},
Adv. Math. \textbf{309} (2017), 436--451. \doi{10.1016/j.aim.2017.01.012}.
\bibitem{dm} S. DeSalvo and G. Menz,
\emph{A robust quantitative local central limit theorem with applications to enumerative combinatorics and random combinatorial structures},
\arx{1610.07664v1} (2016).
\bibitem{fris} B. Fristedt, \emph{The structure of random partitions of large integers},
Trans. Amer. Math. Soc. \textbf{337} (1993), 703--735. \doi{10.1090/S0002-9947-1993-1094553-1}.
\bibitem{gutsch} C. Gutschwager, \emph{The skew diagram poset and components of skew characters},
\arx{1104.0008v1} (2011).
\bibitem{arb} F. Johansson,
\emph{Arb: Efficient Arbitrary-Precision Midpoint-Radius Interval Arithmetic},
\arx{1611.02831v1} (2016).
\bibitem{kr} D.~M. Kane and R.~C. Rhoades,
\emph{A proof of Andrews' conjecture on partitions with no short sequences},
Forum Math. Sigma \textbf{7} (2019), e17. \doi{10.1017/fms.2019.8}.
\bibitem{clique} F.~B. Lyudogovskiy, \emph{The homotopy type of the clique complex of the partition graph},
\arx{2603.14370v1} (2026).
\bibitem{localpaper} F.~B. Lyudogovskiy, \emph{Local Morphology of the Partition Graph},
\arx{2603.18696v1} (2026).
\bibitem{layers} F.~B. Lyudogovskiy, \emph{Simplex Layers and Phase Boundaries in the Partition Graph},
\arx{2603.29988v1} (2026).
\bibitem{support} F.~B. Lyudogovskiy, \emph{Support and Support Jumps in the Partition Graph},
\arx{2604.11837v1} (2026).
\bibitem{jumps} F.~B. Lyudogovskiy, \emph{Jump and Gradient Invariants in the Partition Graph},
\arx{2605.28981v1} (2026).
\bibitem{mixed} F.~B. Lyudogovskiy, \emph{Mixed Moments of Hook Counts in Integer Partitions},
\href{https://hexagonmath.org/2612.13403v1}{Hexagon 2612.13403v1} (2026).
\bibitem{sizes} F.~B. Lyudogovskiy, \emph{How Often Does a Cell Move Change the Number of Part Sizes?}
\href{https://hexagonmath.org/2701.00665v1}{Hexagon 2701.00665v1} (2027).
\bibitem{dlmf} National Institute of Standards and Technology,
\emph{Digital Library of Mathematical Functions},
\href{https://dlmf.nist.gov/23.18\#E5}{23.18.5} and \href{https://dlmf.nist.gov/27.14}{\S27.14}.
\bibitem{omega} the-omega-institute / trureturing,
\href{https://the-omega-institute.github.io/trureturing-mdbook/Blueprint/D5/S3/Combinatorics/Partitions/LyudogovskiyDimensionJump.html}{\emph{A sharp bound on the local simplex dimension jump}},
Theorem 1.1. \href{https://github.com/the-omega-institute/trureturing/pull/35043}{Pull request 35043}, merged 28 November 2026,
\href{https://github.com/the-omega-institute/trureturing/commit/e9d90d1f08212410b5c4cc584d3f00cff8c52d20}{commit e9d90d1}.
\bibitem{yz} M. Yang and D. Zeilberger,
\emph{Systematic counting of restricted partitions},
Integers \textbf{20} (2020), A62. \href{https://sites.math.rutgers.edu/~zeilberg/mamarim/mamarimPDF/rpr.pdf}{Authors' text}.
\bibitem{savage} C.~D. Savage, \emph{Gray code sequences of partitions},
J. Algorithms \textbf{10} (1989), 577--595. \doi{10.1016/0196-6774(89)90007-2}.
\end{thebibliography}
\end{document}